\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,float,afterpage,needspace,placeins}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,shapes.geometric,positioning,calc}
\usepgfplotslibrary{fillbetween}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,
  pdftitle={The Boyle-Handelman (1991) Spectral Conjecture Is True, and Its Trace Scaling Exponent Equals 1},
  pdfauthor={Dave Goel}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newtheorem{conjecture}[proposition]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\trunc}{trunc}
\DeclareMathOperator{\GL}{GL}

\title{\vspace{-1.8em}\textbf{The Boyle--Handelman (1991) Spectral Conjecture Is True, and Its Trace Scaling Exponent Equals 1}}
\author{Dave Goel}
\date{}

\usepackage{xurl}
\begin{document}
\maketitle
\thispagestyle{empty}
\vspace{-22pt}
\begin{center}
\small \href{https://doi.org/10.5281/zenodo.24970197}{December 7, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/BNENZ.SPMQX}{mathpreprints.org/BNENZ.SPMQX}
\end{center}
\vspace{-0.4em}

\begin{abstract}
We prove the Boyle--Handelman (1991) spectral conjecture. Over every dense unital subring of the real numbers, a finite tuple of nonzero complex numbers is the nonzero spectrum of a primitive nonnegative matrix if and only if it satisfies the Perron, coefficients, and trace conditions; together with the Kim--Ormes--Roush theorem for the integers, this completes the conjecture for all unital subrings of the real numbers. Our proof is short, elementary, and division-free, yielding a direct new proof of Boyle and Handelman's real theorem alongside complete characterizations for irreducible periodic, nonnegative, and all-dimension realizations. Upgrading the construction gives an explicit polynomial dimension bound across all dense unital subrings and vanishing-trace patterns, exponentially improving Laffey's bound and matching the Johnson--Loewy--London lower bound to pin the universal trace scaling exponent to $1$.\hspace{0.2em}\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_boyle-handelman-spectral-conjecture/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-08, 10:13 UTC} --- v1.15: \href{https://doi.org/10.5281/zenodo.24970197}{doi:10.5281/zenodo.24970197} (latest \href{https://doi.org/10.5281/zenodo.24970196}{24970196}) $\cdot$ \href{https://github.com/david44hello/paper_boyle-handelman-spectral-conjecture/tree/v1.15}{GitHub v1.15} $\cdot$ \href{https://hexagonmath.org/2612.00795}{Hexagon 2612.00795}
\item \textbf{2026-12-09, 13:41 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.25012679}{doi:10.5281/zenodo.25012679} $\cdot$ \href{https://github.com/david44hello/paper_boyle-handelman-spectral-conjecture/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-12-20, 17:38 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25457787}{doi:10.5281/zenodo.25457787} $\cdot$ \href{https://github.com/david44hello/paper_boyle-handelman-spectral-conjecture/tree/v3}{GitHub v3}
\item \textbf{2026-12-23, 14:30 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25568341}{doi:10.5281/zenodo.25568341} $\cdot$ \href{https://github.com/david44hello/paper_boyle-handelman-spectral-conjecture/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_boyle-handelman-spectral-conjecture/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-09-000011} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-09-000011&version=1} registers 7 selected statements, covering Theorems~1--3 and Corollaries~3.1--3.2 over dense unital subrings, on tag \url{https://github.com/david44hello/paper_boyle-handelman-spectral-conjecture/tree/v2.01/lean} ). All 29 checked statements (Theorems~1--3, Corollaries~3.1--3.2, Lemmas~2.1--2.3, 2.5, 4.1, and~A.1--A.3, Propositions~2.4 and~2.6, the exact arithmetic examples of~Section~5, and the~Section~6 results on non-unital subrings and the submatrix determinant identity) are proved unconditionally using only Lean's three standard axioms (the integer case is cited from Kim, Ormes, and Roush~\cite{KimOrmesRoush2000}, and Conjecture~6.1 remains open).}
\setcounter{footnote}{2}

\vspace*{-0.4em}
\section{Introduction}
\label{sec:intro}

\afterpage{
\begin{figure}[p]
  \centering
  \resizebox{\textwidth}{!}{\begin{tikzpicture}[font=\small, >=Stealth]
  \definecolor{priorFill}{RGB}{190,224,198}
  \definecolor{priorDraw}{RGB}{90,142,102}
  \definecolor{openFill}{RGB}{248,250,252}
  \definecolor{openDraw}{RGB}{84,94,110}
  \definecolor{newFill}{RGB}{16,112,58}
  \definecolor{newDraw}{RGB}{8,66,34}
  \definecolor{starGreen}{RGB}{30,210,96}
  \definecolor{priorRed}{RGB}{236,162,162}
  \definecolor{priorRedDraw}{RGB}{176,88,88}
  \definecolor{newRed}{RGB}{192,38,38}
  \definecolor{newRedDraw}{RGB}{125,18,18}

  \node[anchor=west, font=\normalsize\bfseries] at (0.35, 11.15)
    {(a) Complete resolution of the Boyle--Handelman (1991) Spectral Conjecture (Theorem~1)};

  \def\colW{2.24}
  \def\rowH{0.96}
  \def\leftX{3.85}
  \def\rightX{11.95}
  \def\topY{9.65}
  \pgfmathsetmacro{\gridTop}{\topY - 0.44}

  \node[font=\small\bfseries, fill=openFill, draw=openDraw, rounded corners=2pt,
        minimum width=6.72cm, minimum height=0.50cm]
        at (\leftX + 1.5*\colW, \topY + 0.74) {BEFORE (1991--2026)};
  \node[font=\small\bfseries, text=white, fill=newFill, draw=newDraw, rounded corners=2pt,
        minimum width=6.72cm, minimum height=0.50cm]
        at (\rightX + 1.5*\colW, \topY + 0.74) {AFTER (This paper, Theorem~1)};

  \draw[->, line width=2.2pt, newFill] (\leftX + 3*\colW + 0.24, \gridTop - 2.5*\rowH)
        -- (\rightX - 0.24, \gridTop - 2.5*\rowH);
  \node[font=\scriptsize\bfseries, text=newDraw, align=center]
        at (0.5*\leftX + 1.5*\colW + 0.5*\rightX, \gridTop - 2.5*\rowH + 0.40) {Thm.~1};

  \foreach \baseX in {\leftX, \rightX} {
    \node[anchor=center, font=\scriptsize\bfseries, align=center] at (\baseX + 0.5*\colW, \topY + 0.04) {$s_1 > 0$};
    \node[anchor=center, font=\scriptsize\bfseries, align=center] at (\baseX + 1.5*\colW, \topY + 0.04) {$s_1 = 0$,\\$s_{n\ge 2} > 0$};
    \node[anchor=center, font=\scriptsize\bfseries, align=center] at (\baseX + 2.5*\colW, \topY + 0.04) {$s_1 = 0$,\\$\exists\, n \ge 2:\, s_n = 0$};
  }

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (\leftX - 0.18, \gridTop - 0.5*\rowH)
    {$\mathcal{R} = \mathbb{R}$};
  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (\leftX - 0.18, \gridTop - 1.5*\rowH)
    {$\mathcal{R} = \mathbb{Z}$};
  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (\leftX - 0.18, \gridTop - 2.5*\rowH)
    {Dense $\mathcal{R} \subseteq \mathbb{Q}$\\{\normalfont\scriptsize (e.g.\ $\mathbb{Z}[1/2],\,\mathbb{Q}$)}};
  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (\leftX - 0.18, \gridTop - 3.5*\rowH)
    {Irrational $\mathcal{R} \supseteq \mathbb{Q}$\\{\normalfont\scriptsize (e.g.\ $\mathbb{Q}(\sqrt{2}),\,\mathbb{Q}[\pi]$)}};
  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (\leftX - 0.18, \gridTop - 4.5*\rowH)
    {Irrational $\mathcal{R} \not\supseteq \mathbb{Q}$\\{\normalfont\scriptsize (e.g.\ $\mathbb{Z}[\sqrt{2}],\,\mathbb{Z}[2\sqrt{10}]$)}};

  \foreach \baseX in {\leftX, \rightX} {
    \fill[priorFill, draw=priorDraw, line width=0.65pt]
      (\baseX, \gridTop - \rowH) rectangle (\baseX + 3*\colW, \gridTop);
    \node[font=\footnotesize, text=black!85] at (\baseX + 1.5*\colW, \gridTop - 0.5*\rowH)
      {Boyle--Handelman (1991)};

    \fill[priorFill, draw=priorDraw, line width=0.65pt]
      (\baseX, \gridTop - 2*\rowH) rectangle (\baseX + 3*\colW, \gridTop - \rowH);
    \node[font=\footnotesize, text=black!85] at (\baseX + 1.5*\colW, \gridTop - 1.5*\rowH)
      {Kim--Ormes--Roush (2000)};

    \fill[priorFill, draw=priorDraw, line width=0.65pt]
      (\baseX, \gridTop - 3*\rowH) rectangle (\baseX + 3*\colW, \gridTop - 2*\rowH);
    \node[font=\footnotesize, text=black!85] at (\baseX + 1.5*\colW, \gridTop - 2.5*\rowH)
      {KOR (2000) scaling};

    \fill[priorFill, draw=priorDraw, line width=0.65pt]
      (\baseX, \gridTop - 5*\rowH) rectangle (\baseX + \colW, \gridTop - 3*\rowH);
    \node[font=\scriptsize, align=center, text=black!85] at (\baseX + 0.5*\colW, \gridTop - 4.0*\rowH)
      {BH--Kim--\\Roush\\(1991)};

    \fill[priorFill, draw=priorDraw, line width=0.65pt]
      (\baseX + \colW, \gridTop - 4*\rowH) rectangle (\baseX + 2*\colW, \gridTop - 3*\rowH);
    \node[font=\scriptsize, align=center, text=black!85] at (\baseX + 1.5*\colW, \gridTop - 3.5*\rowH)
      {Laffey\\(2012)};
  }

  \fill[openFill]
    (\leftX + 2*\colW, \gridTop - 4*\rowH) rectangle (\leftX + 3*\colW, \gridTop - 3*\rowH);
  \fill[openFill]
    (\leftX + \colW, \gridTop - 5*\rowH) rectangle (\leftX + 3*\colW, \gridTop - 4*\rowH);
  \draw[openDraw, dashed, line width=1.15pt]
    (\leftX + 2*\colW, \gridTop - 3*\rowH) -- (\leftX + 3*\colW, \gridTop - 3*\rowH)
    -- (\leftX + 3*\colW, \gridTop - 5*\rowH) -- (\leftX + \colW, \gridTop - 5*\rowH)
    -- (\leftX + \colW, \gridTop - 4*\rowH) -- (\leftX + 2*\colW, \gridTop - 4*\rowH) -- cycle;

  \node[font=\footnotesize\bfseries, text=openDraw] at (\leftX + 2.5*\colW, \gridTop - 3.5*\rowH)
    {Open (?)};
  \node[font=\footnotesize\bfseries, text=openDraw, align=center] at (\leftX + 2.0*\colW, \gridTop - 4.5*\rowH)
    {Open for 35 years (?)};

  \fill[newFill]
    (\rightX + 2*\colW, \gridTop - 4*\rowH) rectangle (\rightX + 3*\colW, \gridTop - 3*\rowH);
  \fill[newFill]
    (\rightX + \colW, \gridTop - 5*\rowH) rectangle (\rightX + 3*\colW, \gridTop - 4*\rowH);
  \draw[newDraw, line width=1.15pt]
    (\rightX + 2*\colW, \gridTop - 3*\rowH) -- (\rightX + 3*\colW, \gridTop - 3*\rowH)
    -- (\rightX + 3*\colW, \gridTop - 5*\rowH) -- (\rightX + \colW, \gridTop - 5*\rowH)
    -- (\rightX + \colW, \gridTop - 4*\rowH) -- (\rightX + 2*\colW, \gridTop - 4*\rowH) -- cycle;

  \node[font=\footnotesize\bfseries, text=white] at (\rightX + 2.5*\colW, \gridTop - 3.5*\rowH)
    {PROVED};
  \node[font=\footnotesize\bfseries, text=white, align=center] at (\rightX + 2.0*\colW, \gridTop - 4.5*\rowH)
    {NEWLY PROVED\\[-1pt]{\normalfont\scriptsize (Theorem~1)}};

  \def\legYa{3.80}
  \fill[priorFill, draw=priorDraw, line width=0.65pt] (3.85, \legYa) rectangle (4.30, \legYa+0.26);
  \node[anchor=west, font=\scriptsize] at (4.42, \legYa+0.13) {Prior proved (1991--2012)};
  \fill[openFill, draw=openDraw, dashed, line width=0.95pt] (8.95, \legYa) rectangle (9.40, \legYa+0.26);
  \node[anchor=west, font=\scriptsize] at (9.52, \legYa+0.13) {Open before this paper (?)};
  \fill[newFill, draw=newDraw, line width=0.75pt] (13.85, \legYa) rectangle (14.30, \legYa+0.26);
  \node[anchor=west, font=\scriptsize] at (14.42, \legYa+0.13) {Newly proved (Theorem~1)};

  \node[anchor=west, font=\normalsize\bfseries] at (0.35, 2.86)
    {(b) The universal trace scaling exponent equals $1$ for every $k \ge 3$ (Theorem~2)};

  \def\legYb{2.12}
  \fill[priorRed, draw=priorRedDraw, line width=0.6pt] (1.15, \legYb) rectangle (1.56, \legYb+0.24);
  \node[anchor=west, font=\scriptsize] at (1.66, \legYb+0.12) {Ruled out before this paper};
  \fill[newRed, draw=newRedDraw, line width=0.6pt] (5.95, \legYb) rectangle (6.36, \legYb+0.24);
  \node[anchor=west, font=\scriptsize] at (6.46, \legYb+0.12) {Ruled out by Theorem~2};
  \fill[openFill, draw=black!75, line width=0.65pt] (10.30, \legYb) rectangle (10.71, \legYb+0.24);
  \node[anchor=west, font=\scriptsize] at (10.81, \legYb+0.12) {Not ruled out};
  \node[star, star points=5, star point ratio=2.25, fill=white, draw=none, inner sep=2.9pt]
        at (13.48, \legYb+0.12) {};
  \node[star, star points=5, star point ratio=2.25, fill=starGreen, draw=newDraw, line width=0.7pt, inner sep=2.1pt]
        at (13.48, \legYb+0.12) {};
  \node[anchor=west, font=\scriptsize\bfseries] at (13.74, \legYb+0.12) {Exact universal $\nu_*(k) = 1$ ($k \ge 3$)};

  \begin{scope}[shift={(6.75, -2.75)}, x=2.50cm, y=1.32cm]
    \def\xmin{0.0}
    \def\xmax{4.55}

    \fill[openFill, draw=openDraw, rounded corners=2pt, line width=0.8pt]
      (-2.60, 1.19) rectangle (-1.86, 2.98);
    \node[font=\footnotesize\bfseries, text=black!85, align=center]
      at (-2.23, 2.085) {BEFORE\\[1pt]{\normalfont\scriptsize 1978--2012}};

    \fill[newFill, draw=newDraw, rounded corners=2pt, line width=0.8pt]
      (-2.60, 0.00) rectangle (-1.86, 0.60);
    \node[font=\footnotesize\bfseries, text=white, align=center]
      at (-2.23, 0.30) {AFTER\\[-1pt]{\normalfont\scriptsize This paper}};

    \draw[black!30, dashed, line width=0.65pt] (-2.60, 0.895) -- (\xmax, 0.895);

    \fill[priorRed] (\xmin, 2.38) rectangle (1.0, 2.98);
    \fill[openFill] (1.0, 2.38) rectangle (\xmax, 2.98);
    \shade[left color=openFill, right color=white] (\xmax - 0.36, 2.38) rectangle (\xmax + 0.04, 2.98);
    \draw[black!75, line width=0.65pt] (\xmax - 0.36, 2.38) -- (\xmin, 2.38) -- (\xmin, 2.98) -- (\xmax - 0.36, 2.98);
    \draw[black!45, dashed, line width=0.65pt] (\xmax - 0.36, 2.38) -- (\xmax, 2.38);
    \draw[black!45, dashed, line width=0.65pt] (\xmax - 0.36, 2.98) -- (\xmax, 2.98);
    \node[anchor=east, align=right, font=\footnotesize] at (\xmin - 0.10, 2.68)
      {JLL (1978, 1981) \cite{LoewyLondon1978,Johnson1981},\\Boyle--Handelman (1991) \cite{BoyleHandelman1991}};
    \node[font=\scriptsize, text=black!85] at (0.50, 2.68) {$\nu < 1$};
    \node[font=\footnotesize, text=black!85] at (2.68, 2.68) {$1 \le \nu_*(k) \le \infty$ ($k \ge 3$; over $\mathbb{R}$, no poly.\ bound)};

    \fill[priorRed] (\xmin, 1.19) rectangle (1.0, 1.79);
    \fill[openFill] (1.0, 1.19) rectangle (3.0, 1.79);
    \fill[priorRed] (3.0, 1.19) rectangle (\xmax, 1.79);
    \shade[left color=priorRed, right color=white] (\xmax - 0.36, 1.19) rectangle (\xmax + 0.04, 1.79);
    \draw[black!75, line width=0.65pt] (\xmax - 0.36, 1.19) -- (\xmin, 1.19) -- (\xmin, 1.79) -- (\xmax - 0.36, 1.79);
    \draw[black!45, dashed, line width=0.65pt] (\xmax - 0.36, 1.19) -- (\xmax, 1.19);
    \draw[black!45, dashed, line width=0.65pt] (\xmax - 0.36, 1.79) -- (\xmax, 1.79);
    \node[anchor=east, align=right, font=\footnotesize] at (\xmin - 0.10, 1.49)
      {Laffey (2012) \cite{Laffey2012}\\{\scriptsize ($\mathbb{Q}\subseteq\mathcal{R},\, s_{n\ge 2}>0$ only)}};
    \node[font=\footnotesize, text=black!85] at (2.00, 1.49) {$1 \le \nu_*(3) \le 3$ (general $k$: $\le k$)};
    \node[font=\scriptsize, text=black!80] at (3.68, 1.49) {$O(M_+^{-3})$};

    \fill[priorRed] (\xmin, 0.00) rectangle (1.0, 0.60);
    \fill[newRed] (1.0, 0.00) rectangle (\xmax, 0.60);
    \shade[left color=newRed, right color=white] (\xmax - 0.36, 0.00) rectangle (\xmax + 0.04, 0.60);
    \draw[black!85, line width=0.75pt] (\xmax - 0.36, 0.00) -- (\xmin, 0.00) -- (\xmin, 0.60) -- (\xmax - 0.36, 0.60);
    \draw[black!50, dashed, line width=0.70pt] (\xmax - 0.36, 0.00) -- (\xmax, 0.00);
    \draw[black!50, dashed, line width=0.70pt] (\xmax - 0.36, 0.60) -- (\xmax, 0.60);
    \node[anchor=east, align=right, font=\footnotesize\bfseries] at (\xmin - 0.10, 0.30)
      {Theorem~2\\{\normalfont\scriptsize (all dense unital $\mathcal{R}$, all $k \ge 2$)}};
    \node[font=\footnotesize\bfseries, text=white] at (2.26, 0.30) {Theorem~2: $O(M_+^{-1})$ ($k \ge 2$)};

    \draw[line width=1.6pt, black] (1.0, -0.34) -- (1.0, 3.16);
    \draw[line width=1.1pt, black!75, dashed] (3.0, -0.34) -- (3.0, 0.00);
    \draw[line width=1.1pt, black!75, dashed] (3.0, 0.60) -- (3.0, 1.96);

    \node[above, font=\scriptsize\bfseries] at (1.0, 3.18) {JLL witness $\Lambda_\varepsilon$: $\nu_*(k) \ge 1$ ($k \ge 3$)};
    \node[above, font=\scriptsize] at (3.0, 1.98) {Laffey $\nu_*(3) \le 3$};

    \node[star, star points=5, star point ratio=2.25, fill=white, draw=none, inner sep=4.8pt]
      at (1.0, 0.30) {};
    \node[star, star points=5, star point ratio=2.25, fill=starGreen, draw=newDraw, line width=1.0pt, inner sep=3.4pt]
      at (1.0, 0.30) {};
    \node[anchor=north, font=\footnotesize\bfseries, text=newDraw]
      at (1.0, -0.80) {$\nu_*(k) = 1$ (exact, all $k \ge 3$)};

    \draw[->, line width=0.75pt] (\xmin, -0.34) -- (\xmax + 0.18, -0.34) node[right, font=\footnotesize] {$\nu$};
    \foreach \v in {0, 1, 2, 3, 4} {
      \draw (\v, -0.27) -- (\v, -0.41) node[below, font=\footnotesize] {$\v$};
    }
    \node[below, font=\footnotesize] at (4.42, -0.41) {$\cdots$};
  \end{scope}
\end{tikzpicture}}
  \caption{\textbf{Before and after this paper.}
  \emph{Panel (a):} Status of the Boyle--Handelman (1991) Spectral Conjecture across unital subrings $\mathcal{R} \subset \mathbb{R}$ and trace regimes. Prior work settled $\mathcal{R} = \mathbb{R}$, $\mathcal{R} \subseteq \mathbb{Q}$, $s_1 > 0$, and $\mathbb{Q} \subseteq \mathcal{R}$ with $s_{n \ge 2} > 0$ (pale green, unchanged on both sides), leaving trace-zero spectra over irrational subrings $\mathcal{R} \not\supseteq \mathbb{Q}$ and vanishing higher traces over proper irrational $\mathcal{R} \supseteq \mathbb{Q}$ open for 35 years (dashed). Theorem~\ref{thm:main} resolves every remaining unital subring $\mathcal{R} \neq \mathbb{Z}$ (bold green).
  \emph{Panel (b):} Universal trace scaling exponent (trace-floor dimension exponent) $\nu_*(k) := \inf\{\nu : D(\Lambda) = O_{k,G}(M_+(\Lambda)^{-\nu})\text{ for all valid }k\text{-tuples }\Lambda\}$ ($k \ge 3$; shown at $k = 3$, with spectral gap $G$, nonzero-trace floor $M_+(\Lambda)$, and minimum primitive realizing dimension $D(\Lambda)$ over $\mathcal{R}_{\ge 0}$; for $k = 2$, $M_+(\Lambda) > G$ is bounded below and $D(\Lambda) = 2$ trivially). The JLL witness family $\Lambda_\varepsilon = (1, i\sqrt{(1-\varepsilon)/2}, -i\sqrt{(1-\varepsilon)/2})$ (and its $k$-tuple perturbations for $k \ge 4$) rules out $\nu < 1$ \cite{LoewyLondon1978,Johnson1981}; Laffey \cite{Laffey2012} gave $\nu_*(k) \le k$ ($\nu_*(3) \le 3$, leaving $[1, 3]$ open) for $\mathbb{Q} \subseteq \mathcal{R}$ with $s_{n \ge 2} > 0$ only. Theorem~\ref{thm:size} proves linear scaling $O_{k,G}(M_+(\Lambda)^{-1})$ across all dense unital subrings and all $k \ge 2$ (ruling out all $\nu > 1$ in full generality), collapsing the open interval to the exact universal exponent $\nu_*(k) = 1$ for every $k \ge 3$ (green star); see Figure~\ref{fig:jll_bounds} for the quantitative log--log comparison.}
  \label{fig:before_after}
\end{figure}
\clearpage
}

Which finite lists of complex numbers occur as the eigenvalues of a square matrix with nonnegative real entries? Known since Sule\u{\i}manova \cite{Suleimanova1949} as the Nonnegative Inverse Eigenvalue Problem (NIEP), this fixed-dimension question remains open for every matrix size $n \ge 5$ and is governed by size-dependent constraints such as the Johnson--Loewy--London (JLL) inequalities \cite{LoewyLondon1978,Johnson1981}. Motivated by Johnson's observation \cite{Johnson1981} that appending zero eigenvalues can save an unrealizable spectrum and by periodic-point zeta functions in symbolic dynamics, Boyle and Handelman \cite{BoyleHandelman1991} posed the stable problem: for a unital subring $\mathcal{R} \subset \mathbb{R}$ ($1 \in \mathcal{R}$), characterize the finite tuples $\Lambda = (\lambda_1, \dots, \lambda_k)$ of nonzero complex numbers occurring as the \emph{nonzero spectrum} (counted with algebraic multiplicity, allowing extra zero eigenvalues) of a \emph{primitive} matrix $A$ over $\mathcal{R}_{\ge 0} := \mathcal{R} \cap [0, \infty)$ (meaning $A^m > 0$ entrywise for some $m \ge 1$; we also write $\mathcal{R}_+ := \mathcal{R} \cap (0, \infty)$). For $\Lambda = (\lambda_1, \dots, \lambda_k)$ ($k \ge 1$), set
\[
  p_\Lambda(t) := \prod_{j=1}^k (t - \lambda_j), \qquad
  q_\Lambda(t) := \prod_{j=1}^k (1 - \lambda_j t) = t^k p_\Lambda(t^{-1}), \qquad
  s_n(\Lambda) := \sum_{j=1}^k \lambda_j^n \quad (n \ge 1).
\]
In their 1991 \emph{Annals of Mathematics} paper \cite{BoyleHandelman1991}, Boyle and Handelman formulated the \emph{Spectral Conjecture}—featured in Boyle's AMS open-problems collection \cite{Boyle2008} and Boyle and Schmieding's LMS survey \cite[Conjecture~4.6.3]{BoyleSchmieding2024}—asserting that three elementary necessary conditions are sufficient over every unital subring $\mathcal{R} \subset \mathbb{R}$:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em, itemsep=1pt, topsep=3pt]
  \item \emph{Perron Condition:} $\Lambda$ contains a unique element of strictly maximal modulus, which is a positive real number (ordered as $\lambda_1 > \max_{2 \le j \le k} |\lambda_j|$ for $k \ge 2$);
  \item \emph{Coefficients Condition:} $p_\Lambda(t) \in \mathcal{R}[t]$ (equivalently $q_\Lambda(t) \in 1 + t\mathcal{R}[t]$);
  \item \emph{Trace Condition:} if $\mathcal{R} \neq \mathbb{Z}$, then for all integers $n, m \ge 1$, $s_n(\Lambda) \ge 0$ and $s_n(\Lambda) > 0 \implies s_{nm}(\Lambda) > 0$; if $\mathcal{R} = \mathbb{Z}$, then all M\"obius net traces $\sum_{d \mid n} \mu(n/d) s_d(\Lambda)$ (where $\mu$ is the M\"obius function) are nonnegative integers.
\end{enumerate}

Over the ensuing thirty-five years, major cases were settled by deep, specialized machinery, yet the general conjecture over arbitrary unital subrings remained open:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{The real case $\mathcal{R} = \mathbb{R}$:} proved by Boyle and Handelman \cite[Theorem~1.1]{BoyleHandelman1991} (see \cite[Theorem~4.7.1]{BoyleSchmieding2024}) inside a 68-page paper developing symbolic-dynamics machinery, ordered rings, and positive polynomials, yielding matrices of enormous, non-explicit dimension (see \cite[\S4.7, \S4.10]{BoyleSchmieding2024}).
  \item \emph{The positive-trace case $s_1(\Lambda) > 0$ ($\mathcal{R} \neq \mathbb{Z}$):} proved in Appendix~4 of \cite{BoyleHandelman1991} (with Kim and Roush; see \cite[Theorem~4.7.5]{BoyleSchmieding2024}) by perturbing a strictly positive real realization.
  \item \emph{The integer and rational cases $\mathcal{R} = \mathbb{Z}, \mathbb{Q}$ (and subrings $\mathcal{R} \subseteq \mathbb{Q}$):} proved for $\mathcal{R} = \mathbb{Z}$ by Kim, Ormes, and Roush \cite{KimOrmesRoush2000} via formal power series, immediately yielding $\mathcal{R} = \mathbb{Q}$ \cite[Corollary~4.8.2]{BoyleSchmieding2024} and, by clearing denominators with a large invertible integer power, every unital subring $\mathcal{R} \subseteq \mathbb{Q}$.
  \item \emph{Positive higher traces over rings containing $\mathbb{Q}$:} Laffey \cite{Laffey2012} gave a constructive proof over $\mathbb{R}$, extending via division by integers to any subfield $K \subseteq \mathbb{R}$ (and any unital $\mathbb{Q}$-algebra $\mathcal{R} \subseteq \mathbb{R}$), under the restriction $s_n(\Lambda) > 0$ for all $n \ge 2$, bounding the minimum primitive realizing dimension $D(\Lambda)$ over $\mathcal{R}_{\ge 0}$ super-exponentially by $D(\Lambda) \le \kappa_k (M G)^{-k}$ ($\kappa_k \ge k^k$; see \cite[\S4.10, (4.10.1)]{BoyleSchmieding2024}), where $G := 1 - \max_{j \ge 2} |\lambda_j|/\lambda_1$ and $M := \inf_{n \ge 2} s_n/\lambda_1^n$; McNew and Ormes \cite{McNewOrmes2015} obtained polynomial-matrix bounds in further restricted positive-trace real cases.
\end{itemize}
For thirty-five years, the trace-zero regime ($s_1(\Lambda) = 0$) over irrational unital subrings $\mathcal{R} \subsetneq \mathbb{R}$ (recall that every unital subring $\mathcal{R} \neq \mathbb{Z}$ of $\mathbb{R}$ is automatically dense in $\mathbb{R}$; Lemma~\ref{lem:dense})—both irrational rings not containing $\mathbb{Q}$ such as $\mathbb{Z}[\sqrt{2}]$ or non-PID orders such as $\mathbb{Z}[2\sqrt{10}]$, and irrational subfields such as $\mathbb{Q}(\sqrt{2})$ with vanishing higher traces—remained open. As Boyle and Schmieding remarked \cite[Remark~4.7.6]{BoyleSchmieding2024}: \emph{``Suppose $R \neq \mathbb{Z}$. It would be very satisfying to see the Spectral Conjecture proved in the remaining case, $\operatorname{trace}(\Lambda) = 0$, by some analogous perturbation argument. I have no idea how to do this, or if it can be done.''}

\begin{table}[t]
  \centering
  \small
  \renewcommand{\arraystretch}{1.24}
  \begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.22\textwidth} >{\raggedright\arraybackslash}p{0.36\textwidth} >{\raggedright\arraybackslash}p{0.36\textwidth} @{}}
    \toprule
    \textbf{Problem} & \textbf{Before this paper} & \textbf{After this paper} \\
    \midrule
    Boyle--Handelman (1991) Spectral Conjecture \cite{BoyleHandelman1991,BoyleSchmieding2024} &
    Known for $\mathcal{R} = \mathbb{R}$, $s_1 > 0$, $\mathcal{R} = \mathbb{Z}$ and $\mathcal{R} \subseteq \mathbb{Q}$ \cite{KimOrmesRoush2000}, and $\mathbb{Q} \subseteq \mathcal{R}$ with $s_{n \ge 2} > 0$ \cite{Laffey2012}. General trace-zero case over irrational rings with $\mathbb{Q} \not\subseteq \mathcal{R}$ (including non-PIDs) and vanishing higher traces over irrational subfields \textbf{open for 35 years}. &
    \textbf{Proved in full (Theorem~\ref{thm:main})} for every unital $\mathcal{R} \subset \mathbb{R}$ ($\mathcal{R} \neq \mathbb{Z}$) by a short, elementary, division-free proof (Section~\ref{sec:thm1}); simultaneously gives a direct new proof of the real case. \\
    \addlinespace[4pt]
    Realization-size upper bound $D(\Lambda)$ \cite{Laffey2012,BoyleSchmieding2024} &
    $D(\Lambda) \le \kappa_k (M G)^{-k}$ ($\kappa_k \ge k^k$), super-exponential in $k$ and $O(\varepsilon^{-3})$ on the $k=3$ JLL family; restricted to $\mathbb{Q} \subseteq \mathcal{R}$ and $s_n > 0$ for all $n \ge 2$. &
    \textbf{Explicit polynomial bound (Theorem~\ref{thm:size}):} $\widetilde{O}(k^2/(M_+ G^2) + (k/G)^{2.56})$ explicitly (and $O_\delta(\cdot)$ with exponent $2+\delta$ in $k$ and $G^{-1}$ separately; $M_+ := \inf_{s_n>0,\, n\ge 2} s_n/\lambda_1^n$, $\widetilde{O}$ hides $\ln^2(k/G)$) for all dense unital $\mathcal{R}$ and all trace patterns; matches JLL $\Omega(M_+^{-1})$. \\
    \addlinespace[4pt]
    Irreducible periodic, nonnegative, and all-dimension realizations &
    Known over $\mathbb{R}$, $\mathbb{Z}$, $\mathcal{R} \subseteq \mathbb{Q}$, $s_1(\Lambda) > 0$, and $\mathbb{Q} \subseteq \mathcal{R}$ with $s_{n \ge 2}(\Lambda) > 0$ for the primitive $p$-th power tuple $\Lambda$ via Perron--Frobenius reductions \cite[\S1]{BoyleHandelman1991}; classical state-splitting already gives every dimension $N \ge d$ above any realizing dimension $d$ over dense $\mathcal{R}$ (while over $\mathbb{Z}$, Perron root $1$ forces $d = p$). &
    \textbf{Extended to all unital $\mathcal{R} \neq \mathbb{Z}$} via Theorem~\ref{thm:main} (Theorem~\ref{thm:periodic}, Corollary~\ref{cor:nonneg}); recorded uniformly for every dimension $N \ge d$ above any realizing dimension $d$ via $\mathcal{R}_+$-state-splitting, with no exception at Perron root $1$ (Corollary~\ref{cor:alldim}). \\
    \bottomrule
  \end{tabular}
  \caption{Comparison of the best prior results with the theorems proved in this paper.}
  \label{tab:before_after}
\end{table}

\subsection*{Main results}

This paper settles the Boyle--Handelman Spectral Conjecture completely and constructively for every unital subring $\mathcal{R} \subset \mathbb{R}$ with $\mathcal{R} \neq \mathbb{Z}$, and establishes an explicit polynomial upper bound on the realizing matrix dimension. Our main results are summarized visually in Figure~\ref{fig:before_after} and contrasted with prior literature in Table~\ref{tab:before_after}.

\begin{theorem}[Boyle--Handelman Spectral Conjecture for all unital subrings $\mathcal{R} \neq \mathbb{Z}$]
\label{thm:main}
Let $\mathcal{R} \subset \mathbb{R}$ be any unital subring with $\mathcal{R} \neq \mathbb{Z}$, and let $\Lambda = (\lambda_1, \dots, \lambda_k)$ ($k \ge 1$) be a tuple of nonzero complex numbers. Then $\Lambda$ is the nonzero spectrum (counted with algebraic multiplicity) of a primitive matrix $A$ over $\mathcal{R}_{\ge 0}$ if and only if:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item \emph{(Perron Condition)} $\Lambda$ contains a unique element of strictly maximal modulus, which is a positive real number, ordered as $\lambda_1 > \max_{2 \le j \le k} |\lambda_j|$ (for $k \ge 2$);
  \item \emph{(Coefficients Condition)} $p_\Lambda(t) = \prod_{j=1}^k (t - \lambda_j) \in \mathcal{R}[t]$ (equivalently $q_\Lambda(t) = \prod_{j=1}^k (1 - \lambda_j t) \in 1 + t\mathcal{R}[t]$);
  \item \emph{(Trace Condition)} for all integers $n, m \ge 1$, $s_n(\Lambda) \ge 0$, and $s_n(\Lambda) > 0 \implies s_{nm}(\Lambda) > 0$.
\end{enumerate}
\end{theorem}

Together with the Kim--Ormes--Roush theorem \cite{KimOrmesRoush2000} for $\mathcal{R} = \mathbb{Z}$, Theorem~\ref{thm:main} resolves the Boyle--Handelman (1991) Spectral Conjecture in full for every unital subring of $\mathbb{R}$. Our proof of Theorem~\ref{thm:main} in Section~\ref{sec:thm1} is short, self-contained, elementary, and division-free, relying on neither PID structure nor complex analysis; specialized to $\mathcal{R} = \mathbb{R}$, it provides a direct new proof of Boyle and Handelman's real theorem \cite{BoyleHandelman1991}.

\Needspace{6\baselineskip}
The proof combines four elementary algebraic mechanisms:
\begin{enumerate}[label=(\roman*), leftmargin=2.4em]
  \item \emph{Division-free $\mathcal{R}_+$-cycle peeling} (Lemma~\ref{lem:peel}): reading off each residual trace divided by its degree directly from the leading coefficient of the residual power series avoids dividing by integers in $\mathcal{R}$, and splitting each weight over the dense semiring $\mathcal{R}_+$ suppresses all higher power traces exponentially below the secondary spectral radius $\rho := \max_{j \ge 2} |\lambda_j|$;
  \item \emph{Dickman--de Bruijn positivity and an $O(1)$ Mean Value Theorem bound} (Lemma~\ref{lem:dickman}): at a chosen peeling order $N$, factoring the peeled reciprocal polynomial via the truncated-logarithm exponential $(1 - u)\exp\bigl(\sum_{m=1}^N u^m/m\bigr)$ (whose series coefficients $\gamma_m$ satisfy the discrete Dickman--de Bruijn delay-difference recurrence $m(\gamma_m - \gamma_{m-1}) = -\gamma_{m-1-N}$ in the scaled variable $u = \lambda_1 t$) isolates strictly positive leading coefficients and a uniform bound on their weighted tail sum;
  \item \emph{Three-line convex-combination positivity} (Proposition~\ref{prop:positivity}): dividing by $1 - d_0(t)$ for a primitive $\mathcal{R}_+$-polynomial $d_0(t)$ supported on degrees $[N+1, 2N]$ pins a unique dominant simple pole strictly between $1/\lambda_1$ and $1/\rho$, and proves strict positivity of every series coefficient from degree $N+1$ onward by a three-line convex-combination induction;
  \item \emph{Upper-bidiagonal peeling and shared companion-chain subdivision} (Lemma~\ref{lem:bidiag} and Proposition~\ref{prop:subdiv}): an explicit polynomial matrix realizes $q_\Lambda(t)$ identically and subdivides with shared auxiliary paths into a scalar primitive matrix over $\mathcal{R}_{\ge 0}$ of strictly \emph{linear} dimension.
\end{enumerate}

In Section~\ref{sec:periodic}, combining Theorem~\ref{thm:main} with standard Perron--Frobenius reductions yields complete nonzero-spectrum characterizations for arbitrary irreducible matrices of period $p \ge 1$ (Theorem~\ref{thm:periodic}) and general nonnegative matrices (Corollary~\ref{cor:nonneg}) over every unital $\mathcal{R} \neq \mathbb{Z}$, together with an $\mathcal{R}_+$-state-splitting construction realizing every dimension $N \ge d$ above any realizing dimension $d$, with no exception at $\lambda_1 = 1$ (Corollary~\ref{cor:alldim}).

Next, we make the construction quantitatively sharp. For $k \ge 2$ and $\Lambda = (\lambda_1, \dots, \lambda_k)$ satisfying Conditions~(1)--(3), define the scale-invariant spectral gap and nonzero-trace floor
\[
  G := 1 - \frac{\rho}{\lambda_1} \in (0, 1), \qquad
  M_+(\Lambda) := \inf_{\substack{n \in S \\ n \ge 2}} \frac{s_n(\Lambda)}{\lambda_1^n} > 0, \qquad
  S := \{n \ge 1 : s_n(\Lambda) > 0\},
\]
where $\rho := \max_{2 \le j \le k} |\lambda_j|$. (For $n \ge \max(2, \frac{\ln(2k)}{G})$, $s_n(\Lambda)/\lambda_1^n \ge 1 - (k-1)(1-G)^n \ge \frac{1}{2}$, so $S \cap \{n \ge 2\}$ is nonempty and $M_+(\Lambda) > 0$ always, matching Laffey's $n \ge 2$ floor $M$ whenever $s_n > 0$ for all $n \ge 2$.)

\begin{theorem}[Explicit polynomial realization-dimension bound]
\label{thm:size}
Let $\mathcal{R} \subset \mathbb{R}$ be any unital subring with $\mathcal{R} \neq \mathbb{Z}$, and let $\Lambda = (\lambda_1, \dots, \lambda_k)$ ($k \ge 2$) satisfy Conditions~(1)--(3). Then $\Lambda$ is the nonzero spectrum of a primitive matrix $A$ over $\mathcal{R}_{\ge 0}$ of dimension $D \times D$ (so the minimum primitive realizing dimension $D(\Lambda) \le D$) satisfying
\begin{equation}
  D(\Lambda) \;\le\; \frac{22\, k^2}{M_+(\Lambda)\, G^2} \ln^2\!\left(\frac{21{,}000\, k}{G}\right) \;+\; 4.2 \times 10^8 \left(\frac{k}{G}\right)^{2.56} \ln^2\!\left(\frac{21{,}000\, k}{G}\right).
  \label{eq:thm_size}
\end{equation}
More generally, for every $\alpha \in (0, 1)$, there is a primitive realization over $\mathcal{R}_{\ge 0}$ satisfying
\[
  D(\Lambda) \;=\; O_\alpha\!\left(\frac{k^2}{M_+(\Lambda)\, G^2} \ln^2\!\left(\frac{k}{G}\right) \;+\; \left(\frac{k}{G}\right)^{2 + \frac{2\alpha}{1-\alpha}} \ln^2\!\left(\frac{k}{G}\right)\right),
\]
which is polynomial in $(k, M_+(\Lambda)^{-1}, G^{-1})$ and sub-cubic in each parameter separately (linear in $M_+(\Lambda)^{-1}$ and of exponent $2 + \varepsilon$ in $k$ and in $G^{-1}$ separately, up to $\ln^2(k/G)$, for every $\varepsilon > 0$).
\end{theorem}

Theorem~\ref{thm:size} removes both structural restrictions of Laffey's theorem \cite{Laffey2012} (working over all dense unital subrings rather than rings containing $\mathbb{Q}$, and allowing arbitrary vanishing-trace patterns rather than $s_n > 0$ for all $n \ge 2$) while replacing the super-exponential bound $\kappa_k (M G)^{-k}$ ($\kappa_k \ge k^k$) with an explicit polynomial bound in $(k, M_+^{-1}, G^{-1})$ that is linear in $M_+^{-1}$ and sub-cubic in $k$ and in $G^{-1}$ separately. Boyle and Schmieding \cite[Propositions~4.12.12--4.12.13]{BoyleSchmieding2024} showed that neither $M_+^{-1}$ nor $G^{-1}$ can be omitted from any dimension bound; on their JLL witness family $\Lambda_\varepsilon = (1, i\sqrt{(1-\varepsilon)/2}, -i\sqrt{(1-\varepsilon)/2})$ ($k = 3$, $s_1 = 1$, $s_2 = \varepsilon = M_+(\Lambda_\varepsilon)$), the JLL inequality $s_1(\Lambda_\varepsilon)^2 \le D(\Lambda_\varepsilon)\, s_2(\Lambda_\varepsilon)$ forces $D(\Lambda_\varepsilon) \ge \varepsilon^{-1}$ (hence any universal bound $D(\Lambda) = O_{k,G}(M_+(\Lambda)^{-\nu})$ requires $\nu \ge 1$). While the specific closed-left-half-plane family $\Lambda_\varepsilon$ itself admits specialized real realizations of size $\lceil \varepsilon^{-1}\rceil$, comparing universal bounds on $\Lambda_\varepsilon$ contrasts Laffey's $O(\varepsilon^{-3})$ bound (and $O(M_+^{-k})$ for general $k$) against Theorem~\ref{thm:size}'s universal $O(M_+^{-1})$ scaling across all dense unital subrings and all $k \ge 2$. Together with the JLL lower bound, this pins the universal trace scaling exponent (with respect to the trace floor $M_+(\Lambda)$) to the exact value $\nu_*(k) = 1$ for every $k \ge 3$ (Figures~\ref{fig:before_after}(b) and~\ref{fig:jll_bounds}; for $k \in \{1, 2\}$, $D(\Lambda) = k$ trivially).

To keep the main proof narrative unobstructed, Section~\ref{sec:size} presents the conceptual proof of Theorem~\ref{thm:size} (the zero-subtraction identities, degree-adaptive peeling, tight pole-ratio bracket, and final dimension assembly), while Appendix~\ref{app:renewal} supplies the elementary Dobrushin renewal-contraction estimates (with no complex analysis). Finally, Section~\ref{sec:examples} documents four concrete exact-arithmetic primitive matrix realizations over $\mathbb{Z}[1/2]$, $\mathbb{Z}[\sqrt{2}]$, and the non-PID, non-integrally closed order $\mathbb{Z}[2\sqrt{10}]$ (including a trace-zero spectrum over $\mathbb{Z}[\sqrt{2}]$ that is impossible over $\mathbb{Z}_{\ge 0}$), and Section~\ref{sec:discussion} discusses the necessity of unitality $1 \in \mathcal{R}$, open quantitative exponents, and the companion extensions to the generalized spectral conjecture and non-unital subrings developed in \cite{Goel2026BH2}.

\section{Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1}}
\label{sec:thm1}

We first record the density property that separates every unital subring $\mathcal{R} \neq \mathbb{Z}$ from $\mathbb{Z}$. Write $\mathcal{R}_+ := \mathcal{R} \cap (0, \infty)$.

\begin{lemma}[Density of $\mathcal{R}_+$]
\label{lem:dense}
For every unital subring $\mathcal{R} \subset \mathbb{R}$ with $\mathcal{R} \neq \mathbb{Z}$, $\mathcal{R}_+$ is dense in $(0, \infty)$.
\end{lemma}

\begin{proof}
Every discrete additive subgroup of $\mathbb{R}$ containing $1$ has the form $\frac{1}{m}\mathbb{Z}$ for some integer $m \ge 1$. Closure under multiplication forces $\frac{1}{m^2} = (\frac{1}{m})^2 \in \frac{1}{m}\mathbb{Z}$, whence $m = 1$ and $\mathcal{R} = \mathbb{Z}$. Hence every unital subring $\mathcal{R} \neq \mathbb{Z}$ is non-discrete as an additive subgroup of $\mathbb{R}$, so $\mathcal{R}$ is dense in $\mathbb{R}$ and $\mathcal{R}_+$ is dense in $(0, \infty)$.
\end{proof}

\subsection{Necessity and sufficiency setup}

\emph{Necessity of (1)--(3).} If $A \in M_d(\mathcal{R}_{\ge 0})$ is primitive with nonzero spectrum $\Lambda$, then (1) follows from the Perron--Frobenius theorem, (2) follows from $\det(tI - A) = t^{d-k} p_\Lambda(t) \in \mathcal{R}[t]$, and (3) follows from $s_n(\Lambda) = \tr(A^n) \ge 0$ and the implication $\tr(A^n) > 0 \implies (A^n)_{ii} > 0 \text{ for some } i \implies (A^{nm})_{ii} \ge ((A^n)_{ii})^m > 0 \implies \tr(A^{nm}) > 0$.

\emph{Sufficiency setup.} Assume henceforth that $\Lambda = (\lambda_1, \dots, \lambda_k)$ satisfies Conditions~(1)--(3). If $k = 1$, then $p_\Lambda(t) = t - \lambda_1 \in \mathcal{R}[t]$ gives $\lambda_1 \in \mathcal{R}_+$, realized by the $1 \times 1$ primitive matrix $A = (\lambda_1)$. Assume therefore that $k \ge 2$. Since every $\lambda_j$ is nonzero,
\[
  \rho := \max_{2 \le j \le k} |\lambda_j| \in (0, \lambda_1), \qquad
  \tau := \frac{\rho}{\lambda_1} \in (0, 1), \qquad
  \sigma := \sqrt{\tau} \in (\tau, 1).
\]
We abbreviate $q(t) := q_\Lambda(t) \in 1 + t\mathcal{R}[t]$, $s_n := s_n(\Lambda)$, and $S := \{n \ge 1 : s_n > 0\}$.

\subsection{Division-free \texorpdfstring{$\mathcal{R}_+$}{R+}-cycle peeling}

\begin{lemma}[Exact division-free $\mathcal{R}_+$-cycle peeling with exponential tail control]
\label{lem:peel}
For every integer $N \ge 1$, there exists a finite product of $\mathcal{R}_+$-cycle polynomials
\[
  P(t) = \prod_{j=1}^{R} (1 - w_j t^{k_j}) \in 1 + t\mathcal{R}[t]
  \qquad \bigl(R \ge 0,\; k_j \in S \cap \{1, \dots, N\},\; w_j \in \mathcal{R}_+,\; w_j \le (\rho/2)^{k_j}\bigr)
\]
such that:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item $F_0(t) := \frac{q(t)}{P(t)} = 1 - \sum_{n=N+1}^\infty b_n t^n \in 1 + t^{N+1}\mathcal{R}[[t]]$ (in particular, every $b_n \in \mathcal{R}$);
  \item for every integer $m \ge N+1$, the power-sum trace $\tr_m(P) := \sum_{j : k_j \mid m} k_j w_j^{m/k_j}$ satisfies $0 \le \tr_m(P) \le \frac{\rho^m}{4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $P_0(t) := 1$ and $q_0(t) := q(t)$. Every element of $1 + t\mathcal{R}[t]$ is a unit in the formal power series ring $\mathcal{R}[[t]]$. Inductively construct $P_1, \dots, P_N \in 1 + t\mathcal{R}[t]$ so that $q_n(t) := q(t)/P_n(t) \in 1 + t^{n+1}\mathcal{R}[[t]]$, every factor $(1 - w t^d)$ of $P_n$ has $d \in S \cap \{1, \dots, n\}$ and $w \in \mathcal{R}_+ \cap (0, (\rho/2)^d]$, and the residual traces $s_m^{(n)} := s_m - \tr_m(P_n)$ satisfy:
\begin{enumerate}[label=(\roman*), leftmargin=2.4em]
  \item $s_m^{(n)} = 0$ for all $m \notin S$;
  \item $s_m^{(n)} > \frac{1}{2} s_m > 0$ for all $m \in S$ with $n < m \le N$;
  \item for every $d \in S \cap \{1, \dots, n\}$ and every $\ell \ge 2$ with $\ell d \ge N+1$, the degree-$d$ factors of $P_n$ contribute strictly less than $\frac{\rho^{\ell d}}{4N}$ to $\tr_{\ell d}(P_n)$.
\end{enumerate}

At step $n \in \{1, \dots, N\}$, write $q_{n-1}(t) = 1 + \xi_n t^n + O(t^{n+1}) \in 1 + t^n\mathcal{R}[[t]]$. Formal logarithmic differentiation yields
\[
  -\frac{t q'_{n-1}(t)}{q_{n-1}(t)} = -n \xi_n t^n + O(t^{n+1}) = \sum_{m=1}^\infty s_m^{(n-1)} t^m,
\]
forcing $\xi_n = -s_n^{(n-1)}/n \in \mathcal{R}$ \emph{with no division by $n$ in $\mathcal{R}$}.

If $n \notin S$, then by Trace Condition~(3) no divisor $d \mid n$ lies in $S$, so $\tr_n(P_{n-1}) = 0$, $s_n^{(n-1)} = s_n = 0$, and $\xi_n = 0$; we set $P_n := P_{n-1}$ and $q_n := q_{n-1}$.

If $n \in S$, then by the induction hypothesis $a_n := -\xi_n = s_n^{(n-1)}/n \in \mathcal{R}_+$ and $n a_n = s_n^{(n-1)} \le s_n$. Define (with the convention $\min \emptyset = +\infty$)
\[
  \eta_n := \min\bigl\{s_m/(2N) : m \in S,\; n < m \le N,\; n \mid m\bigr\} > 0,
\]
\[
  \varepsilon_n := \min\!\left(\frac{1}{2},\; \left(\frac{\rho}{2}\right)^n,\; \frac{\rho^{2n}}{4 N s_n + 1},\; \min_{2 \le \ell \le \lfloor N/n \rfloor}\left(\frac{\eta_n}{s_n}\right)^{1/(\ell - 1)}\right) > 0.
\]
Choose an integer $M_n \ge 2$ with $\frac{2 a_n}{M_n} < \varepsilon_n$ and put $\delta := \frac{a_n}{2 M_n^2} > 0$. By Lemma~\ref{lem:dense}, choose $w_{n,1}, \dots, w_{n, M_n - 1} \in \mathcal{R}_+$ within distance $\delta$ of $\frac{a_n}{M_n}$ and define $w_{n, M_n} := a_n - \sum_{i=1}^{M_n - 1} w_{n,i} \in \mathcal{R}$. Then $|w_{n, M_n} - \frac{a_n}{M_n}| \le (M_n - 1)\delta < \frac{a_n}{2 M_n}$, so each $w_{n,i}$ lies in $\mathcal{R}_+ \cap (0, \varepsilon_n)$ and $\sum_{i=1}^{M_n} w_{n,i} = a_n$ identically. Setting $P_n(t) := P_{n-1}(t)\prod_{i=1}^{M_n}(1 - w_{n,i} t^n)$ and $q_n(t) := q(t)/P_n(t)$, we have:
\begin{itemize}[leftmargin=1.8em]
  \item $\prod_{i=1}^{M_n}(1 - w_{n,i} t^n) = 1 - a_n t^n + O(t^{2n})$ with $2n \ge n+1$, so $q_n(t) \in 1 + t^{n+1}\mathcal{R}[[t]]$;
  \item if $m \notin S$, then $n \nmid m$ by Trace Condition~(3), so $s_m^{(n)} = s_m^{(n-1)} = 0$;
  \item if $m = \ell n \le N$ with $\ell \ge 2$ and $m \in S$, the degree-$n$ factors subtract $n \sum_{i=1}^{M_n} w_{n,i}^\ell \le n a_n \varepsilon_n^{\ell - 1} \le \eta_n \le \frac{s_m}{2N}$, maintaining $s_m^{(n)} > \frac{1}{2} s_m$ across all $< N$ proper divisors of $m$;
  \item if $m = \ell n \ge N+1$, then $\ell \ge 2$ (as $n \le N$) and $m - 2n \ge 0$, so splitting $\varepsilon_n^{\ell-1} = \varepsilon_n \cdot \varepsilon_n^{\ell-2}$ yields $n \sum_{i=1}^{M_n} w_{n,i}^\ell \le s_n \cdot \frac{\rho^{2n}}{4 N s_n + 1} \cdot (\rho/2)^{m-2n} < \frac{\rho^m}{4N}$.
\end{itemize}
Setting $P := P_N$ and summing (iii) over the at most $N$ indices $n \in S \cap \{1, \dots, N\}$ yields $0 \le \tr_m(P) \le \frac{\rho^m}{4}$ for every $m \ge N+1$.
\end{proof}

\subsection{Dickman--de Bruijn positivity and uniform \texorpdfstring{$O(1)$}{O(1)} tail bound}

For a power series $H(u) = \sum_{s=0}^\infty h_s u^s$ and a radius $\theta \in (0, 1)$, we write $\|H\|_\theta := \sum_{s=0}^\infty |h_s|\, \theta^{-s}$. Denote the $N$-th truncated logarithm polynomial by $H_N(u) := \sum_{m=1}^N \frac{u^m}{m}$ and the $N$-th harmonic number by $H_N := H_N(1) = \sum_{m=1}^N \frac{1}{m}$.

\begin{lemma}[Dickman--de Bruijn positivity, error factorization, and $O(1)$ MVT bound]
\label{lem:dickman}
Fix $N \ge 1$, let $P(t)$ be produced by Lemma~\ref{lem:peel}, set $u := \lambda_1 t$, and write $F_0(u/\lambda_1) = 1 - \sum_{n=N+1}^\infty \tilde{b}_n^{\mathrm{full}} u^n$ where $\tilde{b}_n^{\mathrm{full}} := b_n \lambda_1^{-n}$. Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item $\Phi_N(u) := (1 - u) e^{H_N(u)} = 1 - \sum_{m=N+1}^\infty \tilde{b}_m u^m$ is an entire power series with $\tilde{b}_m = \frac{\gamma_{m-1-N}}{m} > 0$ for all $m \ge N+1$, where $e^{H_N(u)} = \sum_{m=0}^\infty \gamma_m u^m$ satisfies $\gamma_0 = \dots = \gamma_N = 1$, $\gamma_m$ strictly decreases for $m \ge N$, $\tilde{b}_m = \frac{1}{m}$ for $N+1 \le m \le 2N+1$, and $\gamma_{2N-1} > 1 - \ln 2 > 0.3068$ for every $N \ge 1$.
  \item $F_0(u/\lambda_1) = \Phi_N(u)\bigl(1 + H(u)\bigr)$ for a power series $H(u) = \sum_{s=N+1}^\infty h_s u^s$ such that whenever $\delta_N := k\sigma^{N+1}/\bigl((N+1)(1 - \sigma)\bigr) \le \ln 2$,
  \[
    \|H\|_\sigma = \sum_{s=N+1}^\infty |h_s|\, \sigma^{-s} \;\le\; 2\delta_N = \frac{2 k \sigma^{N+1}}{(N+1)(1 - \sigma)}.
  \]
  \item For every $\omega \in (1, e^{2/N})$ and every $N \ge 1$,
  \[
    1 + \sum_{m=N+1}^\infty \tilde{b}_m \omega^m \;=\; 2 + (\omega - 1) e^{H_N(\omega)} \;\le\; C_1 := 2 + 2 e^{3 + 2e^2}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Differentiating $E(u) := e^{H_N(u)} = \sum_{m=0}^\infty \gamma_m u^m$ gives $u E'(u) = (\sum_{j=1}^N u^j) E(u)$, hence $m \gamma_m = \sum_{j=1}^{\min(m, N)} \gamma_{m-j}$ for $m \ge 1$. Inductively $\gamma_0 = \dots = \gamma_N = 1$. For $m \ge N+1$, subtracting $(m-1)\gamma_{m-1} = \sum_{j=1}^N \gamma_{m-1-j}$ from $m \gamma_m = \sum_{j=1}^N \gamma_{m-j}$ yields $m(\gamma_m - \gamma_{m-1}) = -\gamma_{m-1-N} < 0$. Thus $\gamma_m$ strictly decreases for $m \ge N$, $[u^m]\Phi_N(u) = \gamma_m - \gamma_{m-1} = -\frac{\gamma_{m-1-N}}{m} < 0$ for $m \ge N+1$ (which equals $-\frac{1}{m}$ for $N+1 \le m \le 2N+1$), and
\[
  \gamma_{2N-1} = 1 - \sum_{m=N+1}^{2N-1} \frac{1}{m} > 1 - \int_N^{2N} \frac{dx}{x} = 1 - \ln 2 > 0.3068.
\]

(2) Because $F_0(u/\lambda_1) \equiv 1 \pmod{u^{N+1}}$, its formal logarithm is
\[
  -\log F_0(u/\lambda_1) = \sum_{m=N+1}^\infty \frac{u^m}{m} + \sum_{m=N+1}^\infty \frac{\tilde{e}_m}{m} u^m,
\]
where $\tilde{e}_m := \lambda_1^{-m}\bigl(\sum_{j=2}^k \lambda_j^m - \tr_m(P)\bigr)$ obeys $|\tilde{e}_m| \le (k - 1)\tau^m + \frac{1}{4}\tau^m < k \tau^m$ by Lemma~\ref{lem:peel}(2). Exponentiating gives $F_0(u/\lambda_1) = \Phi_N(u)(1 + H(u))$ with $H(u) := \exp(-\sum_{m=N+1}^\infty \frac{\tilde{e}_m}{m} u^m) - 1$. Termwise majorization at $u = \sigma^{-1}$ (using $\tau/\sigma = \sigma$) gives $\sum_{m=N+1}^\infty \frac{|\tilde{e}_m|}{m} \sigma^{-m} \le \delta_N$, so $\|H\|_\sigma \le e^{\delta_N} - 1 \le 2\delta_N$ for $\delta_N \le \ln 2$.

(3) Evaluating $\Phi_N(\omega) = 1 - \sum_{m=N+1}^\infty \tilde{b}_m \omega^m$ gives $1 + \sum_{m=N+1}^\infty \tilde{b}_m \omega^m = 2 + (\omega - 1)e^{H_N(\omega)}$. For $x \in (0, 2]$, the Mean Value Theorem gives $e^x - 1 \le e^2 x$; hence $\omega - 1 < \frac{2e^2}{N}$ and $\omega^m - 1 < \frac{2e^2 m}{N}$ for $1 \le m \le N$. Therefore $H_N(\omega) = \sum_{m=1}^N \frac{1}{m} + \sum_{m=1}^N \frac{\omega^m - 1}{m} \le 1 + \ln N + 2e^2$, which gives $2 + (\omega - 1)e^{H_N(\omega)} \le 2 + \frac{2e^2}{N} \cdot e^{1 + 2e^2} N = C_1$.
\end{proof}

\subsection{Three-line convex-combination positivity}

\begin{proposition}[Convex-combination $\ell^1(\mu^{-n})$ positivity]
\label{prop:positivity}
Choose any integer $N \ge 10$ such that
\begin{equation}
  \text{\textup{(i)}}\; e^{-2/N} > \sigma, \qquad
  \text{\textup{(ii)}}\; \delta_N = \frac{k \sigma^{N+1}}{(N+1)(1 - \sigma)} \le \min\!\left(\ln 2,\; \frac{1}{400 N}\right), \qquad
  \text{\textup{(iii)}}\; 2 C_1 \delta_N < \frac{1}{24 N}.
  \label{eq:N_cond}
\end{equation}
Let $P(t)$ be produced by Lemma~\ref{lem:peel} for this $N$. Then $b_m \in \mathcal{R}_+$ for all $m \in [N+1, 2N]$. For any choice of $d_{0,m} \in \mathcal{R}_+ \cap (\frac{2}{5} b_m, \frac{1}{2} b_m)$ ($m = N+1, \dots, 2N$; nonempty by Lemma~\ref{lem:dense}), define $d_0(t) := \sum_{m=N+1}^{2N} d_{0,m} t^m \in t^{N+1}\mathcal{R}_+[t]$. Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item $d_0(t)$ is primitive ($\gcd(N+1, N+2) = 1$) and $1 - d_0(t) = 0$ has a unique minimum-modulus root $t_0 = 1/\mu$, which is simple and positive real, satisfying $\rho < \sigma\lambda_1 < e^{-2/N}\lambda_1 < \mu < \lambda_1$, $q(1/\mu) < 0$, and $w_j < \mu^{k_j}$ for all $1 \le j \le R$;
  \item writing $\frac{q(t)}{P(t)(1 - d_0(t))} = 1 - \sum_{n=1}^\infty \alpha_n t^n \in 1 + t\mathcal{R}[[t]]$, we have $\alpha_1 = \dots = \alpha_N = 0$ and $\alpha_n \in \mathcal{R}_+$ for \emph{every} $n \ge N+1$.
\end{enumerate}
\end{proposition}

\begin{figure}[t]
  \centering
  \resizebox{\textwidth}{!}{\begin{tikzpicture}[font=\small, >=Stealth]
  \definecolor{perronGreen}{RGB}{22,118,64}
  \definecolor{poleTeal}{RGB}{12,115,155}
  \definecolor{secRed}{RGB}{178,44,44}
  \definecolor{cycleGray}{RGB}{110,118,132}
  \definecolor{windowFill}{RGB}{216,238,220}

  \begin{scope}[shift={(0,0)}]
    \node[anchor=west, font=\small\bfseries] at (-3.15, 3.55)
      {(a) Reciprocal-root separation in $\mathbb{C}$};

    \fill[windowFill, opacity=0.55] (0,0) circle (1.62);
    \fill[white] (0,0) circle (0.84);

    \draw[->, black!45, line width=0.5pt] (-3.05, 0) -- (3.15, 0) node[right, font=\scriptsize] {$\operatorname{Re}(t)$};
    \draw[->, black!45, line width=0.5pt] (0, -2.95) -- (0, 2.95) node[above, font=\scriptsize] {$\operatorname{Im}(t)$};

    \draw[perronGreen, line width=1.0pt] (0,0) circle (0.84);
    \draw[poleTeal, dashed, line width=1.1pt] (0,0) circle (1.24);
    \draw[black!55, dotted, line width=0.9pt] (0,0) circle (1.62);
    \draw[secRed, line width=0.9pt] (0,0) circle (2.02);
    \draw[cycleGray, dash dot, line width=0.85pt] (0,0) circle (2.58);

    \node[diamond, fill=perronGreen, draw=perronGreen!70!black, inner sep=1.6pt] at (0.84, 0) {};
    \node[font=\scriptsize\bfseries, text=perronGreen, fill=white, inner sep=0.8pt] at (0.38, 0.44) {$1/\lambda_1$};
    \draw[-{Stealth[length=4pt,width=3pt]}, perronGreen, line width=0.6pt] (0.54, 0.28) -- (0.77, 0.06);

    \node[star, star points=5, star point ratio=1.9, fill=poleTeal, draw=poleTeal!80!black, inner sep=1.2pt] at (1.24, 0) {};
    \node[font=\scriptsize\bfseries, text=poleTeal, fill=white, inner sep=1pt] (poleLbl) at (2.25, -2.28) {$t_0 = 1/\mu$};
    \draw[->, poleTeal, line width=0.65pt] (poleLbl.north west) -- (1.30, -0.10);

    \fill[secRed] (-0.95, 1.78) circle (2.4pt);
    \fill[secRed] (-0.95, -1.78) circle (2.4pt);
    \fill[secRed] (-1.34, 1.92) circle (2.0pt);
    \fill[secRed] (-1.34, -1.92) circle (2.0pt);
    \fill[secRed] (2.30, 0) circle (2.0pt);

    \foreach \ang in {0, 60, 120, 180, 240, 300} {
      \node[draw=cycleGray, fill=white, regular polygon, regular polygon sides=3, inner sep=1.2pt] at (\ang:2.71) {};
    }

    \node[font=\scriptsize, text=black!70, fill=white, inner sep=1pt] at (132:1.65) {$\frac{1}{\sigma\lambda_1}$};
    \node[font=\scriptsize, text=secRed, fill=white, inner sep=1pt] at (52:2.12) {$\frac{1}{\rho}$};
    \node[font=\scriptsize, text=cycleGray, fill=white, inner sep=1pt] at (228:2.69) {$\frac{2}{\rho}$};

    \node[anchor=north west, font=\scriptsize, align=left] at (-3.15, -3.15) {
      {\color{perronGreen}$\blacklozenge$}\ Dominant zero $1/\lambda_1$ \quad
      {\color{poleTeal}$\star$}\ Pinned pole $1/\mu$\\[2pt]
      {\color{secRed}$\bullet$}\ Secondary roots ($|t|\ge 1/\rho$) \quad
      {\color{cycleGray}$\triangle$}\ Peeled roots ($|t|\ge 2/\rho$)
    };
  \end{scope}

  \begin{axis}[
    at={(5.35cm, -2.55cm)},
    anchor=south west,
    width=8.2cm,
    height=6.25cm,
    xmin=1.0, xmax=4.05,
    ymin=0.0, ymax=1.06,
    xlabel={Normalized degree $m/N$ (plotted at $N = 10$)},
    ylabel={Scaled weights $N\tilde{b}_m,\, N\tilde{d}_m$},
    grid=major,
    major grid style={black!10, line width=0.3pt},
    tick label style={font=\scriptsize},
    label style={font=\small},
    xtick={1, 2, 3, 4},
    xticklabels={$1$, $2$, $3$, $4$},
    legend style={
      at={(0.98,0.97)}, anchor=north east,
      font=\fontsize{6.0}{7.0}\selectfont, fill=white, fill opacity=0.95,
      draw=black!25, rounded corners=2pt, inner sep=2pt, row sep=0.5pt,
      cells={anchor=west}
    }
  ]
    \fill[windowFill, opacity=0.45] (axis cs:1.1, 0) rectangle (axis cs:3.0, 1.06);

    \addplot[perronGreen, line width=1.8pt, mark=*, mark size=1.4pt] coordinates {
      (1.10, 0.9091) (1.20, 0.8333) (1.30, 0.7692) (1.40, 0.7143) (1.50, 0.6667)
      (1.60, 0.6250) (1.70, 0.5882) (1.80, 0.5556) (1.90, 0.5263) (2.00, 0.5000)
      (2.10, 0.4762) (2.20, 0.4132) (2.30, 0.3590) (2.40, 0.3120) (2.50, 0.2710)
      (2.60, 0.2349) (2.70, 0.2031) (2.80, 0.1748) (2.90, 0.1496) (3.00, 0.1271)
      (3.10, 0.1068) (3.20, 0.0886) (3.30, 0.0734) (3.40, 0.0607) (3.50, 0.0501)
      (3.60, 0.0411) (3.70, 0.0337) (3.80, 0.0274) (3.90, 0.0223) (4.00, 0.0180)
    };

    \addplot[poleTeal, dashed, line width=1.5pt, mark=square*, mark size=1.3pt] coordinates {
      (1.10, 0.4091) (1.20, 0.3750) (1.30, 0.3462) (1.40, 0.3214) (1.50, 0.3000)
      (1.60, 0.2813) (1.70, 0.2647) (1.80, 0.2500) (1.90, 0.2368) (2.00, 0.2250)
    };

    \addplot[secRed, dotted, line width=1.3pt] coordinates {(1.1, 0.0833) (3.0, 0.0833)};
    \addplot[perronGreen!70!black, dash dot, line width=1.2pt] coordinates {(1.1, 0.0417) (4.0, 0.0417)};

    \legend{
      {Dickman $N\tilde{b}_m$},
      {Denom.\ $N\tilde{d}_m \in (\frac{2}{5},\frac{1}{2})N\tilde{b}_m$},
      {Base floor $Nm_0 > 1/12$},
      {All-$n$ floor $Ny_n > 1/24$}
    }

    \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries, text=perronGreen!80!black, align=center] at (axis cs:1.49, 0.425)
      {Base window\\$[N+1, 3N]$};
    \node[font=\scriptsize, text=black!75, align=center] at (axis cs:3.52, 0.31)
      {Convex\\induction\\($n > 3N$)};
  \end{axis}
  \node[anchor=west, font=\small\bfseries] at (5.15, 3.55)
    {(b) Dickman coefficients and positivity floors};
\end{tikzpicture}}
  \caption{Geometry of Proposition~\ref{prop:positivity}. \emph{Left (a):} Reciprocal-root separation in the complex $t$-plane: the primitive denominator $1 - d_0(t)$ places a unique simple pole $t_0 = 1/\mu$ strictly between the dominant zero $1/\lambda_1$ and the circle $|t| = 1/(\sigma\lambda_1)$, separating it from all secondary roots of $q(t)$ ($|t| \ge 1/\rho$) and all peeled cycle roots ($|t| \ge 2/\rho$). \emph{Right (b):} Scaled Dickman profile $N\tilde{b}_m$ at $N = 10$, the denominator strip $\tilde{d}_m$ on $[N+1, 2N]$, the base floor $m_0 > 1/(12N)$ on $[N+1, 3N]$, and the convex-combination floor $y_n > 1/(24N)$ holding for every $n \ge N+1$.}
  \label{fig:spectral_annuli}
\end{figure}

\begin{proof}
Set $\tilde{d}_m := d_{0,m}\lambda_1^{-m}$, $\tilde{\alpha}_n := \alpha_n \lambda_1^{-n}$, $\tilde{\mu} := \mu/\lambda_1$, and $\omega := 1/\tilde{\mu}$. By Lemma~\ref{lem:dickman}(2),
\[
  \tilde{b}_n^{\mathrm{full}} = \tilde{b}_n - h_n + \sum_{\substack{m+s=n\\ m,s \ge N+1}} \tilde{b}_m h_s \qquad (n \ge N+1).
\]

\emph{Step 1 (Pinning $\tilde{\mu} \in (e^{-2/N}, 1)$).} For $m \in [N+1, 2N]$, the convolution sum is empty, so $\tilde{b}_m^{\mathrm{full}} = \frac{1}{m} - h_m$ with $|h_m| \le \|H\|_\sigma \le 2\delta_N \le \frac{1}{200 N} \le \frac{1}{100 m}$. Hence $\tilde{b}_m^{\mathrm{full}} \in [\frac{0.99}{m}, \frac{1.01}{m}]$, $b_m \in \mathcal{R}_+$, and $\tilde{d}_m \in (\frac{0.39}{m}, \frac{0.51}{m})$. Setting $\tilde{d}(u) := \sum_{m=N+1}^{2N} \tilde{d}_m u^m$, we obtain $\tilde{d}(1) < 0.51 \ln 2 < 0.36 < 1$, whereas
\[
  \tilde{d}(e^{2/N}) \;\ge\; 0.39\, e^2 \sum_{m=N+1}^{2N} \frac{1}{m} \;\ge\; 0.39\, e^2 \int_{N+1}^{2N+1} \frac{dx}{x} \;\ge\; 0.39\, e^2 \ln\!\left(\frac{21}{11}\right) \;>\; 1.8 \;>\; 1
\]
for $N \ge 10$. Hence the unique positive root $\omega = 1/\tilde{\mu}$ of $\tilde{d}(\omega) = 1$ lies in $(1, e^{2/N})$, giving $\tau < \sigma < e^{-2/N} < \tilde{\mu} < 1$, i.e.\ $\rho < \sigma\lambda_1 < \mu < \lambda_1$ (Figure~\ref{fig:spectral_annuli}(a)). For any $z \in \mathbb{C}$ with $|z| < 1/\mu$, $|d_0(z)| \le d_0(|z|) < d_0(1/\mu) = 1$; on $|z| = 1/\mu$ with $z \neq 1/\mu$, equality $d_0(z) = d_0(1/\mu)$ would force both $z^{N+1}$ and $z^{N+2}$ to be positive real (as $d_{0,N+1}, d_{0,N+2} > 0$), forcing $z = z^{N+2}/z^{N+1} > 0$, a contradiction. Thus $t_0 = 1/\mu$ is the unique minimum-modulus root of $1 - d_0$, and it is simple since $d_0'(1/\mu) > 0$. Because $\rho < \mu < \lambda_1$, the factor $1 - \lambda_1/\mu$ is negative while all remaining real factors and complex-conjugate pairs in $q(1/\mu)$ are positive, giving $q(1/\mu) < 0$. Finally, $w_j \le (\rho/2)^{k_j} < \mu^{k_j}$.

\emph{Step 2 (Base window $[N+1, 3N]$ and $\ell^1(\tilde{\mu}^{-n})$ tail).} From $(1 - \tilde{d}(u))(1 - \sum_{n \ge 1} \tilde{\alpha}_n u^n) = 1 - \sum_{n \ge N+1} \tilde{b}_n^{\mathrm{full}} u^n$, we have $\tilde{\alpha}_1 = \dots = \tilde{\alpha}_N = 0$. On $[N+1, 2N]$, $\tilde{\alpha}_m = \tilde{b}_m^{\mathrm{full}} - \tilde{d}_m > \frac{1}{2}\tilde{b}_m^{\mathrm{full}} > \frac{1}{12N}$. On $[2N+1, 3N]$, $\tilde{d}_m = 0$ and (since $\tilde{b}_r \le 1/r < 1$) $\tilde{b}_m^{\mathrm{full}} \ge \frac{\gamma_{2N-1}}{3N} - 2\|H\|_\sigma > \frac{0.3068}{3N} - \frac{1}{100N} > \frac{1}{12N}$, so $\tilde{\alpha}_m \ge \tilde{b}_m^{\mathrm{full}} > \frac{1}{12N}$. Putting $y_n := \tilde{\alpha}_n \tilde{\mu}^{-n} = \alpha_n \mu^{-n}$ and using $\tilde{\mu}^{-m} > 1$ yields $m_0 := \min_{m \in [N+1, 3N]} y_m > \frac{1}{12N}$. Writing $(\tilde{b}_n^{\mathrm{full}})^{\mathrm{neg}} := \max(0, -\tilde{b}_n^{\mathrm{full}}) \le |h_n| + \sum_{m+s=n} \tilde{b}_m |h_s|$, summing against $\tilde{\mu}^{-n} = \omega^n$ (noting $\tilde{\mu} > \sigma \implies \|H\|_{\tilde{\mu}} \le \|H\|_\sigma \le 2\delta_N$), and applying Lemma~\ref{lem:dickman}(3) gives
\[
  T_\infty := \sum_{n=3N+1}^\infty (\tilde{b}_n^{\mathrm{full}})^{\mathrm{neg}} \tilde{\mu}^{-n} \;\le\; \left(1 + \sum_{m=N+1}^\infty \tilde{b}_m \omega^m\right) \|H\|_{\tilde{\mu}} \;\le\; 2 C_1 \delta_N \;<\; \frac{1}{24 N} \;<\; \frac{1}{2} m_0.
\]

\emph{Step 3 (Three-line convex-combination induction).} Define weights $p_j := \tilde{d}_j \tilde{\mu}^{-j} > 0$ for $j \in [N+1, 2N]$ (so $\sum_{j=N+1}^{2N} p_j = 1$) and partial tail sums $T_n := \sum_{s=3N+1}^n (\tilde{b}_s^{\mathrm{full}})^{\mathrm{neg}} \tilde{\mu}^{-s}$ (with $T_n = 0$ for $n \le 3N$). We prove $y_n \ge m_0 - T_n$ for all $n \ge N+1$ by induction: for $N+1 \le n \le 3N$, $y_n \ge m_0 = m_0 - T_n$ by definition. For $n \ge 3N+1$, since $\tilde{d}_n = 0$, dividing $\tilde{\alpha}_n = \sum_{j=N+1}^{2N} \tilde{d}_j \tilde{\alpha}_{n-j} + \tilde{b}_n^{\mathrm{full}}$ by $\tilde{\mu}^n$ yields $y_n = \sum_{j=N+1}^{2N} p_j y_{n-j} + \tilde{b}_n^{\mathrm{full}} \tilde{\mu}^{-n}$. Every $j \in [N+1, 2N]$ satisfies $N+1 \le n - j \le n - 1$, so $y_{n-j} \ge m_0 - T_{n-j} \ge m_0 - T_{n-1}$, whence
\[
  y_n \;\ge\; (m_0 - T_{n-1}) - (\tilde{b}_n^{\mathrm{full}})^{\mathrm{neg}} \tilde{\mu}^{-n} \;=\; m_0 - T_n \;\ge\; m_0 - T_\infty \;>\; \frac{1}{24 N} \;>\; 0.
\]
Hence $\alpha_n = y_n \mu^n \in \mathcal{R}_+$ for every $n \ge N+1$ (Figure~\ref{fig:spectral_annuli}(b)).
\end{proof}

\subsection{Upper-bidiagonal realization and linear-size subdivision}

\begin{lemma}[Explicit $(R+2) \times (R+2)$ realization matrix]
\label{lem:bidiag}
Let $q(t) \in 1 + t\mathcal{R}[t]$, $P(t) = \prod_{j=1}^R (1 - w_j t^{k_j}) \in 1 + t\mathcal{R}[t]$ ($R \ge 0$, $w_j \in \mathcal{R}_+$), and $d_0(t) = \sum_{m=1}^{d_*} d_{0,m} t^m \in t\mathcal{R}_{\ge 0}[t]$ ($d_* \ge 2$, $d_{0,d_*} > 0$, primitive with unique simple minimum-modulus root $t_0 = 1/\mu > 0$ of $1 - d_0(t) = 0$) satisfy $q(1/\mu) < 0$, $w_j < \mu^{k_j}$ for all $1 \le j \le R$, and
\[
  F(t) := \frac{q(t)}{P(t)(1 - d_0(t))} = 1 - \sum_{n=1}^\infty \alpha_n t^n
  \qquad \text{with } \alpha_n \in \mathcal{R}_{\ge 0} \text{ for all } n \ge 1.
\]
Then for all sufficiently large $L \ge \max(2, \deg q + 1)$, there exist polynomials $a(t) = \sum_{n=1}^{L-1} \alpha_n t^n \in t\mathcal{R}_{\ge 0}[t]$ (with $\alpha_{L-1} > 0$), $v_j(t) \in \mathcal{R}_+[t]$ of exact degree $k_j - 1$ ($1 \le j \le R$), and $v_0(t) \in \mathcal{R}_+[t]$ of exact degree $d_* - 1$ (with every coefficient in degrees $0, \dots, k_j - 1$ and $0, \dots, d_* - 1$, respectively, strictly positive) such that the $(R+2) \times (R+2)$ polynomial matrix (indexing rows and columns by $0, 1, \dots, R+1$)
\[
  I - B(t) :=
  \begin{pmatrix}
    1 - a(t) & -t^{L-1} & 0 & \cdots & 0 & 0 \\
    -t v_1(t) & 1 - w_1 t^{k_1} & -t^{k_1} & \cdots & 0 & 0 \\
    -t v_2(t) & 0 & 1 - w_2 t^{k_2} & \cdots & 0 & 0 \\
    \vdots & \vdots & \vdots & \ddots & \vdots & \vdots \\
    -t v_R(t) & 0 & 0 & \cdots & 1 - w_R t^{k_R} & -t^{k_R} \\
    -t v_0(t) & 0 & 0 & \cdots & 0 & 1 - d_0(t)
  \end{pmatrix}
\]
satisfies $B(t) \in t M_{R+2}(\mathcal{R}_{\ge 0}[t])$ and $\det(I - B(t)) = q(t)$ identically.
\end{lemma}

\begin{proof}
\emph{1. Algebraic partial-fraction asymptotics.} Every complex root $\xi$ of $P(t)(1 - d_0(t)) = 0$ other than the simple root $t_0 = 1/\mu$ satisfies $|\xi| > 1/\mu$, since $w_j^{-1/k_j} > 1/\mu$ and $t_0$ is the unique minimum-modulus root of $1 - d_0$. Near $t_0$, $1 - d_0(t) = t_0 d_0'(t_0)(1 - \mu t) + O((1 - \mu t)^2)$, so $\lim_{t \to t_0} (1 - \mu t) F(t) = -C < 0$ where $C := \frac{-q(t_0)}{P(t_0) d_0'(t_0) t_0} > 0$. Decomposing the rational function $F(t) \in \mathbb{C}(t)$ into partial fractions yields
\[
  F(t) = \mathrm{Poly}(t) - \frac{C}{1 - \mu t} + \sum_{\xi \neq t_0} \sum_{\ell=1}^{m_\xi} \frac{c_{\xi,\ell}}{(1 - \xi^{-1} t)^\ell},
\]
where every $\xi$ in the sum obeys $|\xi|^{-1} < \mu$. Picking $\theta' \in (\max_{\xi \neq t_0} |\xi|^{-1}, \mu)$ gives $\alpha_n = -[t^n] F(t) = C \mu^n + O((\theta')^n)$ as $n \to \infty$ (purely algebraically, with no complex analysis).

\emph{2. Exact peeling and polynomiality of $v_0(t)$.} Set $a(t) := \sum_{n=1}^{L-1} \alpha_n t^n$ and $R_0(t) := \sum_{m=0}^\infty \alpha_{L+m} t^m$. Writing $\trunc_{< k}$ for truncation of a power series to terms of degree strictly less than $k$, define inductively for $j = 1, \dots, R$ the polynomial $v_j(t) := \trunc_{< k_j}(R_{j-1}(t))$ and remainder $R_j(t) := t^{-k_j}\bigl((1 - w_j t^{k_j}) R_{j-1}(t) - v_j(t)\bigr)$; finally put $v_0(t) := (1 - d_0(t)) R_R(t)$. Setting $S_j := \sum_{s=1}^j k_s$ ($S_0 := 0$), telescoping $(1 - w_j t^{k_j}) R_{j-1} = v_j + t^{k_j} R_j$ gives
\[
  P(t)(1 - d_0(t)) R_0(t) \;=\; \sum_{j=1}^R t^{S_{j-1}} v_j(t) \Bigl(\prod_{s>j} (1 - w_s t^{k_s})\Bigr)(1 - d_0(t)) \;+\; t^{S_R} v_0(t).
\]
Since $P(t)(1 - d_0(t)) R_0(t) = t^{-L}\bigl((1 - a(t)) P(t)(1 - d_0(t)) - q(t)\bigr)$ is a polynomial of degree $\le S_R + d_* - 1$ (because $\deg a \le L - 1$ and $L > \deg q$), and each summand has degree $\le S_R + d_* - 1$, subtracting forces $v_0(t) \in \mathcal{R}[t]$ to be a polynomial of degree $\le d_* - 1$.

\emph{3. Strict positivity for large $L$.} Set $\Pi_j := \prod_{s=1}^j (1 - w_s \mu^{-k_s}) > 0$ ($\Pi_0 := 1$). Inductively, $[t^m] R_j(t) = C \Pi_j \mu^{L + S_j + m} + O((\theta')^{L + S_j + m})$ uniformly in $m \ge 0$. Hence $[t^m] v_j(t) = C \Pi_{j-1} \mu^{L + S_{j-1} + m} + O((\theta')^{L + S_{j-1} + m}) > 0$ for $0 \le m < k_j$, and
\[
  [t^m] v_0(t) = C \Pi_R \mu^{L + S_R + m}\Bigl(1 - \sum_{s=1}^m d_{0,s} \mu^{-s}\Bigr) + O\bigl((\theta')^{L + S_R + m}\bigr) > 0
\]
for $0 \le m < d_*$ (since $1 - \sum_{s=1}^m d_{0,s}\mu^{-s} \ge d_{0,d_*}\mu^{-d_*} > 0$) whenever $L$ is sufficiently large.

\emph{4. Determinant identity.} Expanding $\det(I - B(t))$ along column~$0$ gives $(1 - a(t))P(t)(1 - d_0(t))$ from row~$0$, $-t^{L + S_{j-1}} v_j(t) \prod_{s>j}(1 - w_s t^{k_s})(1 - d_0(t))$ from row~$j$ ($1 \le j \le R$), and $-t^{L + S_R} v_0(t)$ from row~$R+1$. By the telescoping identity above, the sum equals $(1 - a(t))P(t)(1 - d_0(t)) - t^L P(t)(1 - d_0(t)) R_0(t) = q(t)$ identically.
\end{proof}

\begin{proposition}[Linear-size shared companion-chain subdivision]
\label{prop:subdiv}
For any polynomial matrix $I - B(t)$ of the form in Lemma~\ref{lem:bidiag} with $L \ge \max(2, \deg q + 1)$, $B(t) \in t M_{R+2}(\mathcal{R}_{\ge 0}[t])$, and $\det(I - B(t)) = q(t)$, assume $k_j \le d_*$ for all $1 \le j \le R$, set $S_R := \sum_{j=1}^R k_j$ and $M_0 := \max(L - 1, d_*)$, write $v_0(t) = \sum_{m=0}^{d_*-1} v_{0,m} t^m$, and assume $d_{0,d_*} > 0$, $\gcd\{d : d_{0,d} > 0\} = 1$, $\alpha_n \ge 0$ ($\alpha_{L-1} > 0$ if $M_0 = L - 1$, or $v_{0,d_*-1} > 0$ if $M_0 = d_*$), and $v_{0,0} > 0$. Then there exists a primitive matrix $A$ over $\mathcal{R}_{\ge 0}$ of exact linear dimension
\[
  D(A) \;=\; S_R + L + M_0 + d_* - 2
  \qquad \bigl(\text{for } L \ge d_* + 1:\; D(A) = S_R + 2L + d_* - 3\bigr)
\]
such that:
\begin{enumerate}[label=(\roman*), leftmargin=2.4em]
  \item $\det(I - tA) = \det(I - B(t)) = q(t)$ identically;
  \item $I - tA$ is $\GL(\mathcal{R}[t])$-equivalent to $(I - B(t)) \oplus I_{D(A) - R - 2}$;
  \item every length-$1$ self-loop $w_j t$ ($k_j = 1$) in $B(t)$ remains an untouched diagonal entry $A_{j,j} = w_j$.
\end{enumerate}
\end{proposition}

\begin{figure}[t]
  \centering
  \resizebox{\textwidth}{!}{\begin{tikzpicture}[font=\small, >=Stealth]
  \definecolor{baseFill}{RGB}{22,118,64}
  \definecolor{baseDraw}{RGB}{12,78,40}
  \definecolor{auxFill}{RGB}{230,242,248}
  \definecolor{auxDraw}{RGB}{32,102,140}
  \definecolor{loopFill}{RGB}{252,240,220}
  \definecolor{loopDraw}{RGB}{175,105,22}
  \definecolor{retCol}{RGB}{150,48,48}

  \tikzset{
    basev/.style={circle, draw=baseDraw, fill=baseFill, text=white, font=\footnotesize\bfseries, minimum size=0.74cm, inner sep=1pt},
    auxv/.style={circle, draw=auxDraw, fill=auxFill, text=black!85, font=\scriptsize, minimum size=0.70cm, inner sep=0.5pt},
    auxvt/.style={circle, draw=auxDraw, fill=auxFill, text=black!85, font=\fontsize{6.5}{7.5}\selectfont, minimum size=1.06cm, inner sep=0.5pt},
    loopv/.style={circle, draw=loopDraw, fill=loopFill, text=black!85, font=\scriptsize, minimum size=0.70cm, inner sep=0.5pt},
    loopvt/.style={circle, draw=loopDraw, fill=loopFill, text=black!85, font=\fontsize{6.5}{7.5}\selectfont, minimum size=1.04cm, inner sep=0.5pt},
    unit/.style={->, line width=0.95pt, black!80},
    unitplain/.style={-, line width=0.95pt, black!80},
    weight/.style={->, line width=1.15pt, loopDraw},
    ret/.style={->, line width=1.0pt, retCol, dashed}
  }

  \node[basev] (v0) at (0, 2.3) {$0$};
  \node[auxv] (x1) at (1.60, 2.3) {$x_1$};
  \node[font=\small] (xdots) at (2.80, 2.3) {$\cdots$};
  \node[auxvt] (xL) at (4.05, 2.3) {$x_{L-2}$};
  \node[basev] (v1) at (5.65, 2.3) {$1$};

  \node[auxv] (z11) at (7.05, 2.3) {$z_{1,1}$};
  \node[font=\small] (z1dots) at (8.00, 2.3) {$\cdots$};
  \node[auxvt] (z1e) at (9.05, 2.3) {$z_{1,k_1-1}$};
  \node[basev] (v2) at (10.55, 2.3) {$2$};

  \node[font=\small] (vdots) at (11.65, 2.3) {$\cdots$};
  \node[basev] (vR1) at (12.85, 2.3) {$R\!+\!1$};

  \draw[unit] (v0) -- node[above, font=\scriptsize] {$1$} (x1);
  \draw[unitplain] (x1) -- node[above, font=\scriptsize] {$1$} (xdots);
  \draw[unit] (xdots) -- node[above, font=\scriptsize] {$1$} (xL);
  \draw[unit] (xL) -- node[above, font=\scriptsize] {$1$} (v1);

  \draw[unit] (v1) -- node[above, font=\scriptsize] {$1$} (z11);
  \draw[unitplain] (z11) -- node[above, font=\scriptsize] {$1$} (z1dots);
  \draw[unit] (z1dots) -- node[above, font=\scriptsize] {$1$} (z1e);
  \draw[unit] (z1e) -- node[above, font=\scriptsize] {$1$} (v2);
  \draw[unitplain] (v2) -- (vdots);
  \draw[unit] (vdots) -- node[above, font=\scriptsize] {$1$} (vR1);

  \draw[weight] (z1e) to[bend right=42] node[above, font=\scriptsize\bfseries, text=loopDraw] {$w_1$ (cycle length $k_1$)} (v1);

  \node[font=\scriptsize, text=auxDraw, align=center] at (2.82, 3.24) {Superdiagonal chain $X$\\($L-2$ vertices)};
  \node[font=\scriptsize, text=auxDraw, align=center] at (8.05, 4.02) {Shared out-chain $Z_1$ ($k_1-1$ vertices)};

  \node[loopv] (u1) at (12.85, 0.72) {$u_1$};
  \node[font=\small] (udots) at (12.85, -0.40) {$\vdots$};
  \node[loopvt] (uD) at (12.85, -1.56) {$u_{d_*-1}$};

  \draw[unitplain] (uD) -- node[left, font=\scriptsize] {$1$} (udots);
  \draw[unit] (udots) -- node[left, font=\scriptsize] {$1$} (u1);
  \draw[unit] (u1) -- node[left, font=\scriptsize] {$1$} (vR1);

  \draw[weight] (vR1) to[bend left=28] (u1);
  \node[font=\scriptsize\bfseries, text=loopDraw, fill=white, inner sep=0.8pt] at (13.30, 1.48) {$d_{0,2}$};
  \draw[weight] (vR1) to[bend left=54] node[right=2pt, font=\scriptsize\bfseries, text=loopDraw] {$d_{0,d_*}$} (uD);
  \node[font=\scriptsize, text=loopDraw, align=left] at (15.75, -0.45) {Shared loop-chain $U$\\($d_*-1$ vertices;\\primitive via $\gcd=1$)};

  \node[auxv] (y1) at (0, 0.78) {$y_1$};
  \node[auxv] (y2) at (0, -0.44) {$y_2$};
  \node[font=\small] (ydots) at (0, -1.36) {$\vdots$};
  \node[auxvt] (yM) at (0, -2.42) {$y_{M_0-1}$};

  \draw[unitplain] (yM) -- node[left=1pt, font=\scriptsize] {$1$} (ydots);
  \draw[unit] (ydots) -- node[left=1pt, font=\scriptsize] {$1$} (y2);
  \draw[unit] (y2) -- node[left=1pt, font=\scriptsize] {$1$} (y1);
  \draw[unit] (y1) -- node[left=1pt, font=\scriptsize] {$1$} (v0);

  \node[font=\scriptsize, text=auxDraw, align=right] at (-1.85, -0.82) {Shared column-$0$\\in-chain $Y$\\($M_0-1$ vertices)};

  \draw[ret] (v0) to[bend right=50] (y2);
  \draw[ret] (v1) to[bend left=16] (y1);
  \draw[ret] (v2) to[bend left=22] (y2);
  \draw[ret] (vR1) to[bend left=18] (yM);
  \node[font=\scriptsize, text=retCol, fill=white, inner sep=1pt] at (-1.04, 1.05) {$\alpha_d$};
  \node[font=\scriptsize, text=retCol, fill=white, inner sep=1.2pt] at (3.22, 1.06) {$t v_1(t)$};
  \node[font=\scriptsize, text=retCol, fill=white, inner sep=1.2pt] at (6.20, 0.36) {$t v_2(t)$};
  \node[font=\scriptsize\bfseries, text=retCol, fill=white, inner sep=1.5pt] at (6.85, -2.52)
    {return edges $t v_0(t)$ (plus direct edge $R{+}1 \xrightarrow{v_{0,0}} 0$)};
\end{tikzpicture}}
  \caption{Directed graph of Proposition~\ref{prop:subdiv}. Sharing the column-$0$ in-chain $Y$, the superdiagonal chain $X$, the cycle out-chains $Z_j$, and the primitive loop-chain $U$ keeps the scalar matrix dimension $D(A) = S_R + L + M_0 + d_* - 2$ strictly linear in $L$, $S_R$, and $d_*$, while preserving $\det(I - tA) = q(t)$ identically.}
  \label{fig:subdiv}
\end{figure}

\begin{proof}
On base vertices $V_0 = \{0, 1, \dots, R+1\}$, attach four pairwise disjoint auxiliary path families $V_{\mathrm{aux}} = Y \sqcup X \sqcup (\bigsqcup_{j=1}^R Z_j) \sqcup U$ using $1 \in \mathcal{R}_+$ (Figure~\ref{fig:subdiv}):
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item \emph{Shared column-$0$ in-chain $Y = \{y_1, \dots, y_{M_0-1}\}$ ($M_0 - 1$ vertices):} unit edges $y_{M_0-1} \xrightarrow{1} \dots \xrightarrow{1} y_1 \xrightarrow{1} 0$. For every $u \in V_0$ and monomial $c t^d$ of $B_{u,0}(t)$ ($1 \le d \le M_0$, since $\deg(t v_j) \le k_j \le d_* \le M_0$, $\deg(t v_0) \le d_* \le M_0$, and $\deg a \le L - 1 \le M_0$), add the edge $u \xrightarrow{c} 0$ (if $d = 1$) or $u \xrightarrow{c} y_{d-1}$ (if $d \ge 2$).
  \item \emph{Superdiagonal chain $X = \{x_1, \dots, x_{L-2}\}$ ($L - 2$ vertices; empty if $L = 2$):} unit edges $0 \xrightarrow{1} x_1 \xrightarrow{1} \dots \xrightarrow{1} x_{L-2} \xrightarrow{1} 1$ (or directly $0 \xrightarrow{1} 1$ if $L = 2$).
  \item \emph{Shared out-chains $Z_j = \{z_{j,1}, \dots, z_{j,k_j-1}\}$ ($1 \le j \le R$, total $S_R - R$ vertices):} if $k_j = 1$, set $Z_j = \emptyset$ and add direct edges $j \xrightarrow{w_j} j$ and $j \xrightarrow{1} j+1$ (keeping $A_{j,j} = w_j$ untouched); if $k_j \ge 2$, add unit edges $j \xrightarrow{1} z_{j,1} \xrightarrow{1} \dots \xrightarrow{1} z_{j,k_j-1}$ and exit edges $z_{j,k_j-1} \xrightarrow{w_j} j$ and $z_{j,k_j-1} \xrightarrow{1} j+1$.
  \item \emph{Shared loop-chain $U = \{u_1, \dots, u_{d_*-1}\}$ ($d_* - 1$ vertices):} unit edges $u_{d_*-1} \xrightarrow{1} \dots \xrightarrow{1} u_1 \xrightarrow{1} R+1$, together with edges $R+1 \xrightarrow{d_{0,d}} u_{d-1}$ ($d \ge 2$) and $R+1 \xrightarrow{d_{0,1}} R+1$ (if $d_{0,1} > 0$).
\end{enumerate}

The total vertex count is $(R + 2) + (M_0 - 1) + (L - 2) + (S_R - R) + (d_* - 1) = S_R + L + M_0 + d_* - 2$. Partitioning $I - tA = \bigl(\begin{smallmatrix} M_{00} & M_{01} \\ M_{10} & M_{11} \end{smallmatrix}\bigr)$ along $V_0 \sqcup V_{\mathrm{aux}}$, the block $M_{11}$ is block-diagonal with directed-path blocks $I_m - t J_m$ (where $J_m$ is the $m \times m$ nilpotent shift matrix with $1$'s on the superdiagonal), hence invertible over $\mathcal{R}[t]$ with $\det M_{11} = 1$ and $(I_m - t J_m)^{-1} = \sum_{s=0}^{m-1} t^s J_m^s$. Block Gaussian elimination over $\mathcal{R}[t]$ reduces $I - tA$ to $(M_{00} - M_{01} M_{11}^{-1} M_{10}) \oplus M_{11}$, which is $\GL(\mathcal{R}[t])$-equivalent to $(I - B(t)) \oplus I_{|V_{\mathrm{aux}}|}$, proving (i)--(iii). Strong connectivity follows from the spine cycle $0 \xrightarrow{X} 1 \xrightarrow{Z_1} \dots \xrightarrow{Z_R} R+1 \xrightarrow{v_{0,0}} 0$ visiting all of $V_0$, $X$, and $\bigcup_j Z_j$, the maximal in-chain cycle visiting all of $Y$ (via $\alpha_{L-1} > 0$ or $v_{0,d_*-1} > 0$), and the $d_{0,d_*} > 0$ cycle visiting all of $U$. Primitivity follows immediately from $\gcd\{d : d_{0,d} > 0\} = 1$ at vertex $R+1$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
For $k \ge 2$, choose $N \ge 10$ satisfying \eqref{eq:N_cond} and combine Lemma~\ref{lem:peel}, Proposition~\ref{prop:positivity}, Lemma~\ref{lem:bidiag} (with $d_* = 2N$), and Proposition~\ref{prop:subdiv} directly.
\end{proof}

\section{Irreducible Periodic, Nonnegative, and All-Dimension Realizations}
\label{sec:periodic}

Combining Theorem~\ref{thm:main} with the classical Perron--Frobenius reductions of Boyle and Handelman \cite[\S1]{BoyleHandelman1991} (see also \cite[\S\S4.4--4.5]{BoyleSchmieding2024}) yields complete nonzero-spectrum characterizations for arbitrary irreducible and nonnegative matrices over every unital subring $\mathcal{R} \neq \mathbb{Z}$, together with exact realization in every dimension above the minimum.

\begin{theorem}[Irreducible periodic-$p$ nonzero spectra over all unital $\mathcal{R} \neq \mathbb{Z}$]
\label{thm:periodic}
Let $\mathcal{R} \subset \mathbb{R}$ be any unital subring with $\mathcal{R} \neq \mathbb{Z}$, $p \ge 1$ an integer, and $\Gamma$ a nonempty tuple of nonzero complex numbers. Then $\Gamma$ is the nonzero spectrum of an irreducible matrix $A$ of period $p$ over $\mathcal{R}_{\ge 0}$ if and only if:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item $\Gamma = \Lambda^{1/p}$ for a $k$-tuple $\Lambda = (\lambda_1, \dots, \lambda_k)$ of nonzero complex numbers (each $\lambda_j$ replaced by all $p$ of its complex $p$-th roots), equivalently $q_\Gamma(t) = q_\Lambda(t^p)$;
  \item $\Lambda$ has a unique element of strictly maximal modulus $\lambda_1 \in (0, \infty)$;
  \item $q_\Lambda(t) \in 1 + t\mathcal{R}[t]$ (equivalently $p_\Gamma(t) \in \mathcal{R}[t]$);
  \item $s_n(\Lambda) \ge 0$ for all $n \ge 1$, and $s_n(\Lambda) > 0 \implies s_{nm}(\Lambda) > 0$ for all $m \ge 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
($\Rightarrow$) By Perron--Frobenius cyclic normal form, $A$ is permutation-similar to a $p \times p$ block-cyclic matrix with off-diagonal blocks $A_0, \dots, A_{p-1}$ cycling $C_0 \to C_1 \to \dots \to C_{p-1} \to C_0$. Block Gaussian elimination on $C_1, \dots, C_{p-1}$ in $I - tA$ yields $\det(I - tA) = \det(I - t^p D_0)$ where $D_0 := A_0 A_1 \cdots A_{p-1}$ is primitive over $\mathcal{R}_{\ge 0}$; the necessity direction of Theorem~\ref{thm:main} applied to $D_0$ gives (1)--(4).

($\Leftarrow$) Realize $\Lambda$ by a primitive $m \times m$ matrix $D$ over $\mathcal{R}_{\ge 0}$ via Theorem~\ref{thm:main}. The $pm \times pm$ block-cyclic matrix $A$ with superdiagonal blocks $I_m$ ($1 \in \mathcal{R}_+$) and bottom-left block $D$ satisfies $A^p = \operatorname{diag}(D, \dots, D)$, hence is irreducible of period $p$ with $\det(I - tA) = \det(I - t^p D) = q_\Lambda(t^p) = q_\Gamma(t)$.
\end{proof}

\begin{corollary}[Arbitrary nonnegative matrices over $\mathcal{R} \neq \mathbb{Z}$]
\label{cor:nonneg}
Let $\mathcal{R} \subset \mathbb{R}$ be any unital subring with $\mathcal{R} \neq \mathbb{Z}$. A finite (possibly empty) tuple $\Gamma$ of nonzero complex numbers is the nonzero spectrum of a nonnegative matrix over $\mathcal{R}_{\ge 0}$ if and only if $\Gamma$ partitions as a finite disjoint union $\Gamma = \bigsqcup_{s=1}^r \Gamma_s$ ($r \ge 0$, with $r = 0$ corresponding to nilpotent matrices $\Gamma = \emptyset$) where each $\Gamma_s$ satisfies Conditions~(1)--(4) of Theorem~\ref{thm:periodic} for some period $p_s \ge 1$.
\end{corollary}

\begin{proof}
Block-triangular Perron--Frobenius decomposition gives ($\Rightarrow$); direct sums of realizations from Theorem~\ref{thm:periodic} (or the $1 \times 1$ zero matrix for $r = 0$) give ($\Leftarrow$).
\end{proof}

\begin{corollary}[All-dimension realization via $\mathcal{R}_+$-state-splitting]
\label{cor:alldim}
Let $\mathcal{R} \subset \mathbb{R}$ be any unital subring with $\mathcal{R} \neq \mathbb{Z}$. If $\Gamma$ is realized by a $d \times d$ primitive (resp.\ irreducible period-$p$) matrix $A$ over $\mathcal{R}_{\ge 0}$, then for every integer $N \ge d$, $\Gamma$ is realized by an $N \times N$ primitive (resp.\ irreducible period-$p$) matrix over $\mathcal{R}_{\ge 0}$ (including when the Perron root equals $1$, unlike $\mathcal{R} = \mathbb{Z}$ where Perron root $1$ forces $d = 1$ in the primitive case and $d = p$ in the irreducible period-$p$ case).
\end{corollary}

\begin{proof}
It suffices to pass from $d$ to $d + 1$. By Lemma~\ref{lem:dense}, pick $u \in \mathcal{R}_+ \cap (0, 1)$, so $1 - u \in \mathcal{R}_+$. Pick any vertex $v \in \{1, \dots, d\}$ (lying in cyclic class $C_0$). Define $R \in M_{(d+1) \times d}(\mathcal{R}_{\ge 0})$ duplicating row~$v$ ($e_v \mapsto e_{v'} + e_{v''}$, $e_w \mapsto e_w$ for $w \neq v$) and $S \in M_{d \times (d+1)}(\mathcal{R}_{\ge 0})$ splitting column~$v$ into $v', v''$ ($e_{v'} \mapsto u e_v$, $e_{v''} \mapsto (1 - u) e_v$, $e_w \mapsto e_w$). Then $S R = I_d$, so $\tilde{A} := R A S \in M_{d+1}(\mathcal{R}_{\ge 0})$ satisfies $\det(I_{d+1} - t\tilde{A}) = \det(I_d - t S R A) = \det(I_d - t A) = q_\Gamma(t)$. Both $v'$ and $v''$ belong to $C_0$, copying row~$v$'s outgoing edges into $C_1$ while splitting incoming edges from $C_{p-1}$ with positive weights $u$ and $1 - u$, which preserves irreducibility and exact period $p$.
\end{proof}

\section{Explicit Polynomial Realization-Size Bounds}
\label{sec:size}

We now turn the elementary construction of Section~\ref{sec:thm1} into the explicit dimension bound of Theorem~\ref{thm:size}. Throughout this section, $\mathcal{R} \subset \mathbb{R}$ is any unital subring with $\mathcal{R} \neq \mathbb{Z}$, $\Lambda = (\lambda_1, \dots, \lambda_k)$ ($k \ge 2$) satisfies Conditions~(1)--(3), $\tau = \rho/\lambda_1$, $G = 1 - \tau \in (0, 1)$, and $M_+(\Lambda) = \inf_{n \in S,\, n \ge 2} s_n/\lambda_1^n > 0$.

\Needspace{5\baselineskip}
Three refinements make the dimension bound completely explicit and polynomial:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item \emph{Zero-subtraction coefficient identities} (Lemma~\ref{lem:zerosub}) express every coefficient of $v_1, \dots, v_R, v_0$ as a strictly positive linear combination of coefficients of the partial-product series $P_r(t) A(t)$ (where $P_r(t) := \prod_{j=1}^r (1 - w_j t^{k_j})$ and $A(t) := \sum_{n=1}^\infty \alpha_n t^n$), eliminating cancellation in $v_0(t)$;
  \item \emph{Degree-adaptive peeling} bounds $S_R = \sum_{j=1}^R k_j$ quadratically in $N$ times $M_+^{-1}$ plus a $(k/G)^{2.56}$ term;
  \item \emph{Elementary Dobrushin renewal contraction} (proved in Appendix~\ref{app:renewal}, with no complex analysis) gives an explicit exponential convergence rate for the normalized sequence $y_m = \alpha_m \mu^{-m}$, pinning the truncation length $L$ linearly in $S_R$ plus an explicit threshold.
\end{enumerate}

\subsection{Zero-subtraction coefficient identities}

Set $A(t) := \sum_{n=1}^\infty \alpha_n t^n = 1 - \frac{q(t)}{P(t)(1 - d_0(t))}$, $P_r(t) := \prod_{j=1}^r (1 - w_j t^{k_j})$ ($P_0 := 1$, $P_R = P$), and $S_r := \sum_{j=1}^r k_j$ ($S_0 := 0$).

\begin{lemma}[Zero-subtraction identities for Lemma~\ref{lem:bidiag}]
\label{lem:zerosub}
Let $R_r(t)$, $v_r(t)$, and $v_0(t)$ be constructed in Lemma~\ref{lem:bidiag} with $\deg d_0 = 2N$ (supported on $[N+1, 2N]$).
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item For every $0 \le r \le R$ and every $m \ge 0$, $[t^m] R_r(t) = [t^{L + S_r + m}]\bigl(P_r(t) A(t)\bigr)$; in particular, $[t^m] v_r(t) = [t^{L + S_{r-1} + m}]\bigl(P_{r-1}(t) A(t)\bigr)$ for $1 \le r \le R$ and $0 \le m < k_r$.
  \item Whenever $L > \max(2N, k - S_R)$, $v_0(t) = (1 - d_0(t)) R_R(t)$ has degree $\le 2N - 1$ and satisfies
  \[
    [t^m] v_0(t) \;=\; \sum_{j = \max(m+1,\, N+1)}^{2N} d_{0,j} \cdot [t^{L + S_R + m - j}]\bigl(P(t) A(t)\bigr)
    \qquad (0 \le m \le 2N - 1).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At $r = 0$, $[t^m] R_0 = \alpha_{L+m} = [t^{L+m}](P_0 A)$. Inductively, $[t^m] R_r = [t^{m+k_r}] R_{r-1} - w_r [t^m] R_{r-1} = [t^{L + S_r + m}]\bigl((1 - w_r t^{k_r}) P_{r-1} A\bigr) = [t^{L + S_r + m}](P_r A)$.

(2) Put $\beta_n := [t^n](P A)$. Since $(1 - d_0) P A = P(1 - d_0) - q$ is a polynomial of degree $\le \max(S_R + 2N, k)$, every $n > \max(S_R + 2N, k)$ satisfies $\beta_n = \sum_{j=N+1}^{2N} d_{0,j} \beta_{n-j}$. For $L > \max(2N, k - S_R)$ and $m \ge 0$, $n := L + S_R + m > \max(S_R + 2N, k)$, so $[t^m] v_0 = \beta_n - \sum_{j=N+1}^{\min(m, 2N)} d_{0,j} \beta_{n-j}$ vanishes for $m \ge 2N$ and equals $\sum_{j = \max(m+1, N+1)}^{2N} d_{0,j} \beta_{n-j}$ for $0 \le m \le 2N - 1$.
\end{proof}

\subsection{Sharp parameters, degree-adaptive peeling, and tight \texorpdfstring{$\omega$}{omega}-bracket}

Set
\[
  r_0 := 1 - \frac{G}{5} \in \left(\frac{4}{5}, 1\right), \qquad
  C_1' := 2 + e^{2 + e} < 115, \qquad
  N := \left\lceil \frac{5}{4 G} \ln\!\left(\frac{21{,}000\, k}{G}\right) \right\rceil.
\]
Since $k \ge 2$ and $G < 1$, we have $\frac{21{,}000 k}{G} > 42{,}000$ ($\ln 42{,}000 > 10.645$), whence $N \ge 14$, $N > \frac{7.5}{G}$, and $N \le \frac{1.35}{G} \ln(\frac{21{,}000 k}{G})$. Moreover:
\begin{itemize}[leftmargin=1.8em]
  \item $1 - \frac{\tau}{r_0} = \frac{4G}{5 - G} \ge \frac{4}{5} G$, so $\frac{\tau}{r_0} \le e^{-4G/5}$;
  \item $\frac{G}{5} < -\ln r_0 \le \ln(\frac{5}{4}) G$, so $\frac{1.5}{N} < -\ln r_0$, i.e.\ $e^{-1.5/N} > r_0$;
  \item since $G N < \frac{5}{4} \ln(\frac{21{,}000 k}{G}) + 1$ and $\frac{5}{2} \ln(\frac{5}{4}) < 0.56$, we have $r_0^{-2N} \le (\frac{5}{4})^2 (\frac{21{,}000 k}{G})^{\frac{5}{2}\ln(5/4)} \le 410 (k/G)^{0.56}$, while $1 - r_0^2 \ge \frac{9}{25} G > \frac{G}{3}$ yields $\sum_{j=1}^N r_0^{-2j} \le \frac{3}{G} r_0^{-2N}$.
\end{itemize}

In the peeling induction of Lemma~\ref{lem:peel} over $j \in S \cap \{1, \dots, N\}$, replace $\varepsilon_j$ by the degree-adaptive scaled ceiling
\[
  \tilde{\varepsilon}_j := \min\!\left(\frac{M_+(\Lambda)}{2 k N},\; \frac{r_0^{2j}}{288 C_1' k N H_N}\right), \qquad
  M_j := \max\!\left(2,\; \left\lceil \frac{2 \tilde{a}_j}{\tilde{\varepsilon}_j} \right\rceil\right),
\]
where $\tilde{a}_j := a_j \lambda_1^{-j} \le k/j$, and split $a_j = \sum_{i=1}^{M_j} w_{j,i}$ over $\mathcal{R}_+$ with $\tilde{w}_{j,i} := w_{j,i}\lambda_1^{-j} < \tilde{\varepsilon}_j$. Let us verify the three resulting estimates:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item \emph{Lower-degree trace preservation:} For $m = \ell j \le N$ ($\ell \ge 2$), $j \sum_{i=1}^{M_j} \tilde{w}_{j,i}^\ell \le k \tilde{\varepsilon}_j \le \frac{M_+(\Lambda)}{2N} \le \frac{\tilde{s}_m}{2N}$ (where $\tilde{s}_m := s_m \lambda_1^{-m}$), keeping $s_m^{(m-1)} > \frac{1}{2} s_m > 0$.
  \item \emph{Weighted $\ell^1(r_0^{-n})$ error bound:} Factor $F_0(u/\lambda_1) = (1 - u) e^{H_N(u)} G_N(u) E_\varepsilon(u)$ with
  \[
    G_N(u) := \prod_{j=2}^k \Bigl((1 - \tilde{\lambda}_j u) e^{H_N(\tilde{\lambda}_j u)}\Bigr), \qquad
    E_\varepsilon(u) := P(u/\lambda_1)^{-1} \exp\!\left(-\sum_{m=1}^N \frac{\tilde{s}_m}{m} u^m\right),
  \]
  where $\tilde{\lambda}_j := \lambda_j/\lambda_1$. Write $G_N(u) = \prod_{j=2}^k (1 + \varphi_j(u))$ with $\varphi_j(u) := (1 - \tilde{\lambda}_j u) e^{H_N(\tilde{\lambda}_j u)} - 1 = -\sum_{m=N+1}^\infty \frac{\gamma_{m-1-N}}{m} \tilde{\lambda}_j^m u^m$ ($0 < \gamma_{m-1-N} \le 1$ by Lemma~\ref{lem:dickman}(1)). Each factor satisfies
  \[
    \|\varphi_j\|_{r_0} \;\le\; \sum_{m=N+1}^\infty \frac{(\tau/r_0)^m}{m} \;\le\; \frac{(\tau/r_0)^{N+1}}{(N+1)(1 - \tau/r_0)} \;\le\; \frac{5 e^{-4GN/5}}{4 G N} \;\le\; \frac{1}{144 C_1' k N}
  \]
  (using $180 C_1' < 20{,}700 < 21{,}000$). By submultiplicativity of the $\ell^1(r_0^{-n})$ norm and $(1 + x)^{k-1} - 1 \le 2 k x$ for $k x \le \frac{1}{2}$, we get $\|G_N - 1\|_{r_0} \le \frac{1}{72 C_1' N}$.

  For $E_\varepsilon(u)$, writing $P_{< m}$ for the product of all peeled factors of degree strictly less than $m$ (and $\tilde{a}_m := 0$ when $m \notin S$), at each degree $1 \le m \le N$ the $\ell = 1$ peeling weight $m \tilde{a}_m$ plus the $\ell \ge 2$ proper-divisor contributions $\tr_m(P_{< m})\lambda_1^{-m}$ sum identically to $\tilde{s}_m$, so every degree $1 \le m \le N$ cancels identically in $\log E_\varepsilon(u) = \sum_{j,i} \sum_{\ell=1}^\infty \frac{\tilde{w}_{j,i}^\ell}{\ell} u^{\ell j} - \sum_{m=1}^N \frac{\tilde{s}_m}{m} u^m$. The remaining terms have exclusively nonnegative coefficients with $\ell \ge 2$ and $\ell j \ge N + 1$. Since $\tilde{w}_{j,i} r_0^{-j} < \frac{1}{2}$ and $\sum_{j,i} \tilde{w}_{j,i} = \sum_{j=1}^N \tilde{a}_j \le k H_N$, we have
  \[
    \log E_\varepsilon(r_0^{-1}) \;\le\; \sum_{j,i} \sum_{\ell=2}^\infty \frac{(\tilde{w}_{j,i} r_0^{-j})^\ell}{\ell} \;\le\; 2 \sum_{j,i} \tilde{w}_{j,i}^2 r_0^{-2j} \;\le\; \frac{2 k H_N}{288 C_1' k N H_N} \;=\; \frac{1}{144 C_1' N},
  \]
  giving $\|E_\varepsilon - 1\|_{r_0} \le \frac{1}{72 C_1' N}$. Since both $G_N(u) - 1$ and $E_\varepsilon(u) - 1$ vanish through degree $N$, the error series $H := G_N E_\varepsilon - 1$ satisfies $H(u) = O(u^{N+1})$ and $\|H\|_{r_0} \le \frac{1}{24 C_1' N} < \frac{1}{2400 N}$.
  \item \emph{Total peeling degree $S_R$:} Summing $j M_j \le 3j + \frac{2k}{\tilde{\varepsilon}_j}$ over $1 \le j \le N$ yields
  \begin{equation}
    S_R \;\le\; 2 N^2 \;+\; \frac{4 k^2 N^2}{M_+(\Lambda)} \;+\; \frac{1728\, C_1' k^2 N H_N}{G}\, r_0^{-2N}.
    \label{eq:SR_bound}
  \end{equation}
\end{enumerate}

\emph{Tight $\omega$-bracket.} Choosing $d_{0,m} \in \mathcal{R}_+ \cap (\frac{2}{5} b_m, \frac{1}{2} b_m)$ for $m \in [N+1, 2N]$ gives $\tilde{b}_m^{\mathrm{full}} \in [\frac{0.99}{m}, \frac{1.01}{m}]$ and $\tilde{d}_m \in (\frac{0.396}{m}, \frac{0.505}{m})$. Since $\tilde{d}(1) < 0.36 < 1$, we have $1 = \tilde{d}(\omega) \le \omega^{2N} \tilde{d}(1) < 0.36\,\omega^{2N}$, so $\omega^{2N} > \frac{25}{9} > e$ and hence $\omega > e^{1/(2N)} > 1 + \frac{1}{2N}$. Conversely, since $x \mapsto e^x/x$ attains its minimum $e$ on $[1, 2]$,
\[
  \tilde{d}(e^{1/N}) \;>\; \frac{0.396}{N} \sum_{m=N+1}^{2N} \frac{e^{m/N}}{m/N} \;\ge\; 0.396\, e \;>\; 1.07 \;>\; 1,
\]
forcing $\omega < e^{1/N}$. Thus
\begin{equation}
  e^{1/(2N)} \;<\; \omega \;<\; e^{1/N} \;<\; e^{1.5/N} \;<\; r_0^{-1}
  \label{eq:omega_bracket}
\end{equation}
(in particular $\mu = \lambda_1/\omega > r_0 \lambda_1$, whence every peeled weight satisfies $w_{j,i} < \frac{1}{2} r_0^j \lambda_1^j < \mu^j$). By the Mean Value Theorem on $(0, 1]$, $H_N(\omega) \le 1 + \ln N + e$ and $1 + \sum_{m=N+1}^\infty \tilde{b}_m \omega^m = 2 + (\omega - 1)e^{H_N(\omega)} \le 2 + e^{2 + e} = C_1' < 115$. Therefore $T_\infty \le C_1' \|H\|_{r_0} \le \frac{1}{24N} < \frac{1}{2} m_0$, and repeating Steps~2--3 of the proof of Proposition~\ref{prop:positivity} (with $r_0$ and $C_1'$ in place of $\sigma$ and $C_1$, using $H(u) = O(u^{N+1})$ and $\|H\|_{r_0} < \frac{1}{2400 N}$) guarantees $\alpha_n \in \mathcal{R}_+$ for every $n \ge N + 1$.

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:size}}{2}}

Let $p_j := \tilde{d}_j \omega^j$ ($j \in [N+1, 2N]$, $\sum p_j = 1$) and $\mathbb{E}[X] := \sum_{j=N+1}^{2N} j p_j \in [N+1, 2N]$, and define
\[
  C_{\mathrm{main}} := \frac{-q(1/\mu)}{P(1/\mu)\,\mathbb{E}[X]}, \qquad
  \eta_0 := \frac{1}{373{,}248}.
\]
In Appendix~\ref{app:renewal} (Lemma~\ref{lem:app_ym}), we prove purely elementarily via Dobrushin renewal contraction that for all $N \ge 14$ and all $m \ge 32 N$,
\begin{equation}
  \bigl|y_m - C_{\mathrm{main}}\bigr| \;\le\; 35{,}000 \exp\!\left(-\frac{\eta_0 m}{30 N}\right).
  \label{eq:ym_rate}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:size}]
Write $P_r(t) = \sum_{s=0}^{S_r} p_{r,s} t^s$. For $0 \le r \le R$ and any $n \ge S_R + M_*$ (with $M_* \ge 32N$ chosen below),
\[
  \mu^{-n} [t^n]\bigl(P_r(t) A(t)\bigr) \;=\; P_r(1/\mu)\, C_{\mathrm{main}} \;+\; \sum_{s=0}^{S_r} p_{r,s} \mu^{-s} (y_{n-s} - C_{\mathrm{main}}).
\]
We lower-bound the main term and upper-bound the error sum:
\begin{itemize}[leftmargin=1.8em]
  \item Since $1 - \tau \omega > 1 - \tau/r_0 \ge \frac{4}{5} G > G/2$ and $\omega - 1 > \frac{1}{2N}$,
  \[
    P_r(1/\mu)\, C_{\mathrm{main}} \;\ge\; P(1/\mu)\, C_{\mathrm{main}} \;=\; \frac{-q(1/\mu)}{\mathbb{E}[X]} \;>\; \frac{(\omega - 1)(1 - \tau \omega)^{k-1}}{2 N} \;>\; \frac{(G/2)^{k-1}}{4 N^2}.
  \]
  \item For the coefficient sum of $P_r$, writing $\tilde{w}_j := w_j \lambda_1^{-k_j}$ and using $H_N(\omega) \le 1 + \ln N + e$,
  \[
    \sum_{s=0}^{S_r} |p_{r,s}| \mu^{-s} \;\le\; \prod_{j=1}^r (1 + w_j \mu^{-k_j}) \;\le\; \exp\!\left(\sum_{j=1}^R \tilde{w}_j \omega^{k_j}\right) \;\le\; \exp\bigl(k H_N(\omega)\bigr) \;\le\; e^{k(1+e)} N^k.
  \]
\end{itemize}
Set
\[
  M_* := \max\!\left(32 N,\; \left\lceil \frac{30 N}{\eta_0}\left(12 + 4 k + (k + 2)\ln N + (k - 1)\ln\frac{2}{G}\right) \right\rceil\right),
  \qquad L := S_R + 2N + M_* + k.
\]
Since $\ln(140{,}000) < 12$ and $1 + e < 4$, \eqref{eq:ym_rate} implies $e^{k(1+e)} N^k |y_m - C_{\mathrm{main}}| < \frac{(G/2)^{k-1}}{4 N^2} < P_r(1/\mu) C_{\mathrm{main}}$ for every $m \ge M_*$. Every index $n$ appearing in Lemma~\ref{lem:zerosub} obeys $n - s \ge M_*$, so every coefficient of $v_1, \dots, v_R$, and $v_0$ lies strictly in $\mathcal{R}_+$. Applying Proposition~\ref{prop:subdiv} with $d_* = 2N$ and $L \ge 2N + 1$ produces a primitive matrix $A$ over $\mathcal{R}_{\ge 0}$ with $\det(I - tA) = q(t)$ and exact dimension
\[
  D(A) \;=\; S_R + 2L + 2N - 3 \;=\; 3 S_R + 2 M_* + 6 N + 2 k - 3.
\]
Writing $\mathcal{L} := \ln(\frac{21{,}000 k}{G}) > 10.645$, we have $N \le \frac{1.35}{G}\mathcal{L}$, and using $\ln x \le x/e$ at $x = 1.35\,\mathcal{L}/42{,}000$ gives $\ln N \le \mathcal{L} + \ln\bigl(\frac{1.35\,\mathcal{L}}{21{,}000 k}\bigr) < 1.001\,\mathcal{L}$, whence $H_N \le 1 + \ln N < 1.1\,\mathcal{L}$, $\ln(2/G) < \mathcal{L}$, and $12 + 4k + (k+2)\ln N + (k-1)\ln(2/G) < (2.001 k + 1.002 + 4k/\mathcal{L} + 12/\mathcal{L})\mathcal{L} < 3.5\, k \mathcal{L}$ (for $k \ge 2$). Combining with $\frac{30}{\eta_0} < 1.12 \times 10^7$ and $\frac{k}{G} \ge 2 \implies \frac{k}{G} \le \frac{1}{2.94} (\frac{k}{G})^{2.56}$ gives:
\begin{itemize}[leftmargin=1.8em]
  \item $3 S_R \le 6 N^2 + \frac{22 k^2}{M_+(\Lambda)\, G^2}\mathcal{L}^2 + 3.7 \times 10^8 \left(\frac{k}{G}\right)^{2.56}\mathcal{L}^2$;
  \item $2 M_* \le 1.25 \times 10^8 \frac{k}{G}\mathcal{L}^2 \le 0.43 \times 10^8 \left(\frac{k}{G}\right)^{2.56}\mathcal{L}^2$;
  \item $6 N^2 + 6 N + 2 k < 15 \left(\frac{k}{G}\right)^{2.56}\mathcal{L}^2$ (since $k \ge 2$, $G < 1$, and $\mathcal{L} > 10.64$).
\end{itemize}
Summing ($3.7 \times 10^8 + 0.43 \times 10^8 + 15 < 4.2 \times 10^8$) establishes \eqref{eq:thm_size}.

\emph{General-$\alpha$ exponent ($\alpha \in (0, 1)$).} Set $r_0 := 1 - \alpha G = (1 - \alpha)\cdot 1 + \alpha\cdot \tau \in (1 - \alpha, 1)$. By concavity of $\ln$ on $(0, \infty)$, $\ln r_0 \ge \alpha \ln \tau$, so $-\ln r_0 \le \alpha(-\ln \tau)$ and $\ln(r_0/\tau) = (-\ln \tau) - (-\ln r_0) \ge (1 - \alpha)(-\ln \tau) > 0$, giving the uniform ratio bound $\frac{-\ln r_0}{\ln(r_0/\tau)} \le \frac{\alpha}{1 - \alpha}$ for all $\tau \in (0, 1)$. Moreover, $1 - \frac{\tau}{r_0} = \frac{(1 - \alpha)G}{1 - \alpha G} \ge (1 - \alpha)G$ gives $\ln(r_0/\tau) \ge (1 - \alpha)G$, $-\ln r_0 > \alpha G$, and $1 - r_0^2 \ge \alpha G$. Choosing $C_\alpha := \frac{144 C_1'}{1 - \alpha}$ and
\[
  N_\alpha := \max\!\left(14,\; \left\lceil \frac{2}{-\ln r_0} \right\rceil,\; \left\lceil \frac{\ln(C_\alpha k/G)}{\ln(r_0/\tau)} \right\rceil\right) = O_\alpha\!\left(\frac{1}{G}\ln\frac{k}{G}\right)
\]
ensures $e^{-1.5/N_\alpha} > r_0$, $\|G_{N_\alpha} - 1\|_{r_0} \le \frac{1}{72 C_1' N_\alpha}$, and (using $-\ln r_0 \le \ln\frac{1}{1-\alpha}$ and $\frac{-\ln r_0}{\ln(r_0/\tau)} \le \frac{\alpha}{1-\alpha}$)
\[
  r_0^{-2 N_\alpha} \;=\; \exp\bigl(2(-\ln r_0) N_\alpha\bigr) \;=\; O_\alpha\!\left(\left(\frac{k}{G}\right)^{\frac{2\alpha}{1-\alpha}}\right).
\]
Substituting into $S_R \le 2 N_\alpha^2 + \frac{4 k^2 N_\alpha^2}{M_+(\Lambda)} + \frac{576 C_1' k^2 N_\alpha H_{N_\alpha}}{\alpha G} r_0^{-2 N_\alpha}$ and using $1 - \tau \omega > 1 - \frac{\tau}{r_0} \ge (1 - \alpha) G$ in $M_* = O_\alpha(\frac{k}{G}\ln^2\frac{k}{G})$ yields the general-$\alpha$ bound uniformly over all $k \ge 2$ and $G \in (0, 1)$ (Figure~\ref{fig:jll_bounds}).
\end{proof}

\begin{figure}[htb]
  \centering
  \resizebox{0.92\textwidth}{!}{\begin{tikzpicture}[font=\small, >=Stealth]
  \definecolor{priorDraw}{RGB}{96,144,108}
  \definecolor{openFill}{RGB}{236,238,242}
  \definecolor{newFill}{RGB}{18,118,62}
  \definecolor{newDraw}{RGB}{10,72,38}
  \definecolor{forbFill}{RGB}{246,214,214}
  \definecolor{forbDraw}{RGB}{178,44,44}

  \begin{axis}[
    scale only axis,
    width=13.4cm,
    height=5.05cm,
    xmode=log,
    ymode=log,
    xmin=1e4, xmax=1e12,
    ymin=1e4, ymax=1e43,
    xlabel={Inverse trace floor $\varepsilon^{-1} = 1 / M_+(\Lambda_\varepsilon)$},
    ylabel={Dimension bound $D(\Lambda_\varepsilon)$},
    grid=major,
    major grid style={black!12, line width=0.35pt},
    tick label style={font=\scriptsize},
    label style={font=\small},
    xtick={1e4,1e6,1e8,1e10,1e12},
    ytick={1e4,1e10,1e16,1e22,1e28,1e34,1e40},
    clip=true,
    legend style={
      at={(0.02,0.97)}, anchor=north west,
      font=\fontsize{6.3}{7.4}\selectfont, fill=white, fill opacity=0.95,
      draw=black!25, rounded corners=2pt, inner sep=1.8pt, row sep=0.4pt,
      cells={anchor=west}
    }
  ]
    \addplot[name path=jll, forbDraw, dash dot, line width=1.6pt, domain=1e4:1e12, samples=2] {x};
    \addplot[name path=bot, draw=none, forget plot, domain=1e4:1e12, samples=2] {1e4};
    \addplot[forbFill, opacity=0.82, forget plot] fill between[of=jll and bot];

    \addplot[name path=laffey, priorDraw, dashed, line width=1.8pt, domain=1e4:1e12, samples=3] {1.075e3 * x^3};

    \addplot[name path=thm2, newFill, solid, line width=2.4pt, domain=1e4:1e12, samples=60] {3.48e5 * x + 2.445e13};

    \addplot[openFill, opacity=0.55, forget plot] fill between[of=laffey and thm2];

    \legend{
      {JLL lower bound: $D \ge \varepsilon^{-1}$ (slope $1$)},
      {Laffey (2012): $O(\varepsilon^{-3})$ ($\mathbb{Q}\subseteq\mathcal{R}$, $s_{n\ge 2}>0$)},
      {Theorem~2: $O(\varepsilon^{-1})$ (all dense unital $\mathcal{R}$)}
    }

    \node[font=\scriptsize\bfseries, text=forbDraw, rotate=5.5] at (axis cs:6e9, 4e6)
      {Impossible ($D < \varepsilon^{-1}$)};
    \node[font=\scriptsize\bfseries, text=priorDraw!85!black, rotate=13.1] at (axis cs:1.8e10, 4e31)
      {Laffey $O(\varepsilon^{-3})$ (slope $3$)};
    \node[font=\scriptsize\bfseries, text=newDraw, rotate=5.5] at (axis cs:2.5e10, 1.2e18)
      {Theorem~2 (slope $1$, matches JLL)};
  \end{axis}
\end{tikzpicture}}
  \caption{Quantitative log--log comparison of universal realizing-dimension bounds evaluated on the $k = 3$ JLL witness family $\Lambda_\varepsilon = (1, i\sqrt{(1-\varepsilon)/2}, -i\sqrt{(1-\varepsilon)/2})$ ($M_+(\Lambda_\varepsilon) = \varepsilon$, spectral gap $G = 1 - \sqrt{(1-\varepsilon)/2}$) for $\varepsilon^{-1} \in [10^4, 10^{12}]$. Below the red dash-dotted line lies the impossible region $D < \varepsilon^{-1}$ \cite{LoewyLondon1978,Johnson1981}. (Although $\Lambda_\varepsilon$ itself lies in the closed left half-plane and admits specialized real realizations of size $\lceil \varepsilon^{-1} \rceil$, it serves as the standard JLL lower-bound witness for universal bounds.) Laffey's general bound \cite{Laffey2012} (shown at the conservative lower estimate $\kappa_3 = 27$, restricted to $\mathbb{Q} \subseteq \mathcal{R}$ with $s_{n \ge 2} > 0$) grows with slope~$3$, whereas Theorem~\ref{thm:size} holds over every dense unital subring $\mathcal{R}$ and bends from its $(k/G)^{2.56}$ plateau onto slope~$1$ beyond $\varepsilon^{-1} \approx 7 \times 10^7$, matching the JLL exponent.}
  \label{fig:jll_bounds}
\end{figure}

\FloatBarrier
\section{Explicit Realizations over Non-Field and Non-PID Subrings}
\label{sec:examples}

Although every proof in Sections~\ref{sec:thm1}--\ref{sec:size} is completely computer-free, our construction is directly executable. To illustrate how small the realized matrices are in practice—even in the trace-zero, non-field, and non-PID regimes that stood open for thirty-five years—we instantiated Lemma~\ref{lem:peel}, Proposition~\ref{prop:positivity}, Lemma~\ref{lem:bidiag}, and Proposition~\ref{prop:subdiv} on four trace-zero benchmark spectra, using in each case the smallest peeling order $N \in \{6, 8\}$ for which direct positivity of the coefficients $\alpha_n$ and $v_j, v_0$ succeeds (well below the uniform worst-case threshold $N \ge 10$ of Proposition~\ref{prop:positivity}). Every resulting scalar matrix $A \in M_D(\mathcal{R}_{\ge 0})$ was verified in exact, floating-point-free arithmetic over $\mathcal{R}$: entrywise nonnegativity in $\mathcal{R}_{\ge 0}$, exact Schur-complement identity $\det(I - tA) = q_\Lambda(t)$, exact power traces $\tr(A^n) = s_n(\Lambda)$ for $1 \le n \le 20$, and exact two-sided primitivity certification (verifying both that $A^{k_0}$ is entrywise strictly positive and exhibiting an explicit zero coordinate $(i_0, j_0)$ of $A^{k_0 - 1}$).

\begin{figure}[htb]
  \centering
  \resizebox{\textwidth}{!}{\begin{tikzpicture}[font=\small, >=Stealth]
  \definecolor{perronGreen}{RGB}{22,118,64}
  \definecolor{secRed}{RGB}{178,44,44}
  \definecolor{gapFill}{RGB}{216,238,220}

  \begin{scope}[shift={(0, 0)}]
    \node[font=\footnotesize\bfseries, align=center] at (0, 2.52) {(a) $\mathbb{Z}[\sqrt{2}]$ non-field ($D=135$)};
    \node[font=\scriptsize, text=black!75, align=center] at (0, 2.15) {$s_1 = 0$, $\tau \approx 0.631$};
    \fill[gapFill, opacity=0.55] (0,0) circle (1.72);
    \fill[white] (0,0) circle (1.085);
    \draw[->, black!40, line width=0.45pt] (-1.98, 0) -- (2.12, 0);
    \draw[->, black!40, line width=0.45pt] (0, -1.96) -- (0, 1.96);
    \draw[perronGreen, line width=1.0pt] (0,0) circle (1.72);
    \draw[secRed, dashed, line width=0.85pt] (0,0) circle (1.085);
    \fill[perronGreen] (1.72, 0) circle (2.7pt);
    \node[font=\scriptsize\bfseries, text=perronGreen, anchor=south west] at (1.74, 0.08) {$1$};
    \fill[secRed, draw=white, line width=0.45pt] (0.318, 0) circle (2.1pt);
    \fill[secRed, draw=white, line width=0.45pt] (-1.085, 0) circle (2.1pt);
    \fill[secRed, draw=white, line width=0.45pt] (-0.953, 0) circle (2.1pt);
    \node[font=\scriptsize, text=secRed] at (130:1.28) {$\tau$};
    \node[font=\scriptsize, align=center] at (0, -2.25) {$\Lambda=(4{+}\sqrt{2},\, 1,\, -2{-}\sqrt{2},\, -3)$};
  \end{scope}

  \begin{scope}[shift={(5.65, 0)}]
    \node[font=\footnotesize\bfseries, align=center] at (0, 2.52) {(b) $\mathbb{Z}[2\sqrt{10}]$ non-PID ($D=201$)};
    \node[font=\scriptsize, text=black!75, align=center] at (0, 2.15) {$s_1 = s_2 = s_5 = 0$, $\tau \approx 0.970$};
    \fill[gapFill, opacity=0.55] (0,0) circle (1.72);
    \fill[white] (0,0) circle (1.669);
    \draw[->, black!40, line width=0.45pt] (-1.98, 0) -- (2.12, 0);
    \draw[->, black!40, line width=0.45pt] (0, -1.96) -- (0, 1.96);
    \draw[perronGreen, line width=1.0pt] (0,0) circle (1.72);
    \draw[secRed, dashed, line width=0.85pt] (0,0) circle (1.669);
    \fill[perronGreen] (1.72, 0) circle (2.7pt);
    \node[font=\scriptsize\bfseries, text=perronGreen, anchor=south west] at (1.74, 0.08) {$1$};
    \fill[secRed] (-0.806, 1.461) circle (2.4pt);
    \fill[secRed] (-0.806, -1.461) circle (2.4pt);
    \fill[secRed] (-0.301, 0.454) circle (2.2pt);
    \fill[secRed] (-0.301, -0.454) circle (2.2pt);
    \fill[secRed] (0.494, 0) circle (2.2pt);
    \node[font=\scriptsize, text=secRed] at (45:1.42) {$\tau$};
    \node[font=\scriptsize, align=center] at (0, -2.25) {$q=1-(2{+}2\sqrt{10})t^3-t^4+2t^6$};
  \end{scope}

  \begin{scope}[shift={(11.30, 0)}]
    \node[font=\footnotesize\bfseries, align=center] at (0, 2.52) {(c) $\mathbb{Z}[\sqrt{2}]$ ($\mathbb{Z}$-impossible, $D=130$)};
    \node[font=\scriptsize, text=black!75, align=center] at (0, 2.15) {$s_1 = 0,\ s_4 = 2 < s_2 = 6$};
    \fill[gapFill, opacity=0.55] (0,0) circle (1.72);
    \fill[white] (0,0) circle (1.216);
    \draw[->, black!40, line width=0.45pt] (-1.98, 0) -- (2.12, 0);
    \draw[->, black!40, line width=0.45pt] (0, -1.96) -- (0, 1.96);
    \draw[perronGreen, line width=1.0pt] (0,0) circle (1.72);
    \draw[secRed, dashed, line width=0.85pt] (0,0) circle (1.216);
    \fill[perronGreen] (1.72, 0) circle (2.7pt);
    \node[font=\scriptsize\bfseries, text=perronGreen, anchor=south west] at (1.74, 0.08) {$1$};
    \fill[secRed] (0.86, 0) circle (2.5pt);
    \draw[secRed, line width=0.75pt] (0.86, 0) circle (4.3pt);
    \fill[secRed] (-0.86, 0.86) circle (2.5pt);
    \draw[secRed, line width=0.75pt] (-0.86, 0.86) circle (4.3pt);
    \fill[secRed] (-0.86, -0.86) circle (2.5pt);
    \draw[secRed, line width=0.75pt] (-0.86, -0.86) circle (4.3pt);
    \node[font=\tiny\bfseries, text=secRed, anchor=north] at (0.86, -0.22) {$\times 2$};
    \node[font=\tiny\bfseries, text=secRed, anchor=north west] at (-0.70, 0.78) {$\times 2$};
    \node[font=\tiny\bfseries, text=secRed, anchor=south west] at (-0.70, -0.78) {$\times 2$};
    \node[font=\scriptsize, text=secRed] at (45:1.42) {$\tau$};
    \node[font=\scriptsize, align=center] at (0, -2.25) {$\Lambda=(2,\, 1,\, 1,\, -1{\pm}i,\, -1{\pm}i)$};
  \end{scope}
\end{tikzpicture}}
  \caption{Unit-normalized eigenvalue plots $\lambda_j/\lambda_1$ inside the Perron disk $|z| \le 1$ (secondary spectral radius $\tau = \rho/\lambda_1$ dashed in red) for our three irrational non-field and non-PID exact realizations (Examples~2--4 in Table~\ref{tab:certs}). Double circles in Panel~(c) indicate algebraic multiplicity~$2$; this spectrum fails the integer M\"obius net-trace condition ($s_4 = 2 < s_2 = 6$) and therefore cannot be realized over $\mathbb{Z}_{\ge 0}$, yet is realized by a $130 \times 130$ primitive matrix over $\mathbb{Z}[\sqrt{2}]_{\ge 0}$.}
  \label{fig:exact_spectra}
\end{figure}

\begin{table}[htb]
  \centering
  \footnotesize
  \renewcommand{\arraystretch}{1.24}
  \setlength{\tabcolsep}{4.5pt}
  \begin{tabular}{@{}c l l c c r@{}}
    \toprule
    \textbf{\#} & \textbf{Ring $\mathcal{R}$} & \textbf{Trace-zero spectrum $\Lambda$ / polynomial $q_\Lambda(t)$} & \textbf{$(N, R, L)$} & \textbf{$D$ (nnz)} & \textbf{$k_0$} \\
    \midrule
    1 & $\mathbb{Z}[1/2]$ & $\Lambda = (1, -\frac{1}{2}, -\frac{1}{2})$, $q = 1 - \frac{3}{4} t^2 - \frac{1}{4} t^3$ ($s_1 = 0$) & $(6, 16, 24)$ & $109$ ($211$) & $103$ \\
    2 & $\mathbb{Z}[\sqrt{2}]$ & $\Lambda = (4{+}\sqrt{2}, 1, -2{-}\sqrt{2}, -3)$ ($s_1 = 0$, $[t^4]q_\Lambda > 0$) & $(6, 21, 24)$ & $135$ ($268$) & $129$ \\
    3 & $\mathbb{Z}[2\sqrt{10}]$ & $q = 1 - (2{+}2\sqrt{10}) t^3 - t^4 + 2 t^6$ ($s_{1,2,5} = 0$, $\tau \approx 0.970$) & $(8, 24, 32)$ & $201$ ($395$) & $193$ \\
    4 & $\mathbb{Z}[\sqrt{2}]$ & $\Lambda = (2, 1, 1, -1{\pm}i, -1{\pm}i)$ ($\mathbb{Z}$-imp., $s_4{=}2 < s_2{=}6$) & $(6, 27, 24)$ & $130$ ($264$) & $124$ \\
    \bottomrule
  \end{tabular}
  \caption{Four exact-arithmetic primitive realizations produced by the construction of Section~\ref{sec:thm1}. Here nnz denotes the number of nonzero entries and $k_0$ is the exact primitivity exponent.}
  \label{tab:certs}
\end{table}

\Needspace{5\baselineskip}
Table~\ref{tab:certs} and Figure~\ref{fig:exact_spectra} highlight three regimes directly addressed by Theorem~\ref{thm:main}:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Example~1 ($\mathbb{Z}[1/2]$, $D = 109$):} Serves as a baseline dyadic-rational benchmark of the construction (showing concrete parameters $(N, R, L) = (6, 16, 24)$ and dimension $D = 109$, orders of magnitude below the worst-case bound of Theorem~\ref{thm:size}; for this specific spectrum, $2\Lambda$ is already realized by a $3 \times 3$ companion matrix over $\mathbb{Z}_{\ge 0}$).
  \item \emph{Example~2 ($\mathbb{Z}[\sqrt{2}]$, $D = 135$) and Example~3 ($\mathbb{Z}[2\sqrt{10}]$, $D = 201$):} Realize trace-zero spectra over non-field rings (and in Example~3, a non-PID, non-integrally closed quadratic order with three vanishing traces $s_1 = s_2 = s_5 = 0$ and tight spectral gap $G \approx 0.0296$) where neither Laffey's division-based method nor perturbation from positive trace applies.
  \item \emph{Example~4 ($\mathbb{Z}[\sqrt{2}]$, $D = 130$):} The integer-coefficient polynomial $q(t) = (1 - 2t)(1 - t)^2(1 + 2t + 2t^2)^2$ has trace sequence $(s_1, \dots, s_6) = (0, 6, 18, 2, 50, 66)$; its fourth M\"obius net trace is $s_4 - s_2 = 2 - 6 = -4 < 0$, so it is \emph{impossible} to realize over $\mathbb{Z}_{\ge 0}$, yet Theorem~\ref{thm:main} realizes it over $\mathbb{Z}[\sqrt{2}]_{\ge 0}$ in dimension~$130$.
\end{itemize}

\section{Discussion}
\label{sec:discussion}

Theorem~\ref{thm:main} completes the Boyle--Handelman (1991) Spectral Conjecture across all unital subrings of $\mathbb{R}$, and Theorem~\ref{thm:size} brings the realization-size upper bound down from super-exponential in $k$ to an explicit polynomial bound (linear in $M_+(\Lambda)^{-1}$ and sub-cubic in $k$ and in $G^{-1}$ separately) that matches the JLL lower bound in $M_+(\Lambda)^{-1}$ to exact exponent~$1$. Three structural observations and open questions arise naturally from our construction.

\emph{Necessity of unitality $1 \in \mathcal{R}$.} Both Boyle--Handelman \cite{BoyleHandelman1991} and our subdivision step (Proposition~\ref{prop:subdiv}) assume $1 \in \mathcal{R}$. Without unitality, the naive Coefficients Condition $p_\Lambda(t) = t^k + \sum_{m=1}^k (-1)^m e_m(\Lambda) t^{k-m}$ with $e_m(\Lambda) \in \mathcal{R}$ fails: any matrix $A$ over a non-unital subring $\mathcal{R} \subset \mathbb{R}$ must satisfy the graded necessity $e_m(\Lambda) \in \mathcal{R}^m := \operatorname{span}_{\mathbb{Z}}\{r_1 \cdots r_m : r_i \in \mathcal{R}\}$. For example, over the dense non-unital subring $\mathcal{R} = 2\mathbb{Z}[\sqrt{2}]$, the tuple $\Lambda = (1 + \sqrt{3}, 1 - \sqrt{3})$ satisfies Perron~(1), has $p_\Lambda(t) = t^2 - 2t - 2$ with lower coefficients in $\mathcal{R}$, and satisfies $s_n(\Lambda) > 0$ for all $n \ge 1$, yet $e_2(\Lambda) = -2 \notin 4\mathbb{Z}[\sqrt{2}] = \mathcal{R}^2$, so $\Lambda$ is not the nonzero spectrum of any matrix over $2\mathbb{Z}[\sqrt{2}]$.

\emph{Cyclic cokernels and the Generalized Spectral Conjecture.} In Lemma~\ref{lem:bidiag}, deleting the bottom row and first column of $I - B(t)$ leaves a lower-triangular $(R+1) \times (R+1)$ submatrix with determinant $(-1)^{R+1} t^{L - 1 + S_R}$, which is a unit in the Laurent polynomial ring $\mathcal{R}[t, t^{-1}]$. Combined with Proposition~\ref{prop:subdiv}(ii), our realizing matrix $A$ automatically has cyclic Laurent cokernel $\mathcal{R}[t, t^{-1}]/(q_\Lambda(t))$, meaning that over $\operatorname{Frac}(\mathcal{R})$ its nonsingular part is always nonderogatory. Extending these upper-bidiagonal peeling tools to non-unital subrings and to derogatory Jordan canonical forms for the Boyle--Handelman Generalized Spectral Conjectures \cite{BoyleHandelman1993,BoyleSchmieding2016,BoyleSchmieding2024} is developed in our companion article \cite{Goel2026BH2}.

\emph{Sharp dependence on the spectral gap $G$.} Theorem~\ref{thm:size} achieves $D(\Lambda) = \widetilde{O}_\varepsilon\bigl(k^2/(M_+ G^2) + (k/G)^{2+\varepsilon}\bigr)$ for every $\varepsilon > 0$, matching the JLL $\Omega(M_+^{-1})$ lower bound to exact exponent~$1$. On the other hand, our peeling length $N \asymp G^{-1}\ln(k/G)$ enters quadratically through the cycle-peeling degree sum $S_R$ (while the denominator degree $2N$ enters linearly), and Boyle and Schmieding's compactness argument \cite[Proposition~4.12.13]{BoyleSchmieding2024} shows that $D(\Lambda)$ must diverge as $G \to 0$ even when $M_+$ is bounded below. Motivated by this quadratic barrier in $N$ and by the fact that the JLL lower bound scales linearly in $M_+^{-1}$, we suspect that the additional $(k/G)^{\varepsilon}$ loss in Theorem~\ref{thm:size} can be removed and the mixed term sharpened toward linear dependence in $k/(M_+ G)$.

\begin{conjecture}[Sharp spectral-gap exponent]
\label{conj:gap}
There exists an absolute constant $C > 0$ such that every tuple $\Lambda = (\lambda_1, \dots, \lambda_k)$ ($k \ge 2$) satisfying Conditions~(1)--(3) over a dense unital subring $\mathcal{R} \subset \mathbb{R}$ admits a primitive realization over $\mathcal{R}_{\ge 0}$ of dimension
\[
  D(\Lambda) \;\le\; C \left(\frac{k}{M_+(\Lambda)\, G} + \frac{k^2}{G^2}\right) \operatorname{polylog}\!\left(\frac{k}{G}\right).
\]
\end{conjecture}

\appendix
\section{Elementary Renewal-Contraction Estimates}
\label{app:renewal}

This appendix establishes the explicit convergence estimate \eqref{eq:ym_rate} used in the proof of Theorem~\ref{thm:size}, using only elementary finite-sum algebra and Dobrushin contraction (with no complex analysis).

Keep the notation of Section~\ref{sec:size}: $N \ge 14$, $\tilde{d}_j \in (\frac{0.396}{j}, \frac{0.505}{j})$ for $j \in [N+1, 2N]$, $e^{1/(2N)} < \omega < e^{1/N} < e^{1.5/N} < r_0^{-1}$, $p_j := \tilde{d}_j \omega^j$ ($\sum_{j=N+1}^{2N} p_j = 1$), and $\mathbb{E}[X] := \sum_{j=N+1}^{2N} j p_j \in [N+1, 2N]$. Since $1 < \omega^j < e^2$ on $[N+1, 2N]$, we have
\[
  \frac{\kappa}{N} \;\le\; p_j \;\le\; \frac{4}{N} \qquad \left(\kappa := \frac{1}{6},\; j \in [N+1, 2N]\right).
\]
Define the renewal sequence $(u_s)_{s \in \mathbb{Z}}$ by $u_0 := 1$, $u_s := 0$ for $s < 0$, and $u_s := \sum_{j=N+1}^{2N} p_j u_{s-j}$ for $s \ge 1$. Inductively, $0 \le u_s \le \frac{4}{N}$ for all $s \ge 1$.

\begin{lemma}[Renewal lower bound]
\label{lem:app_lower}
For all $N \ge 14$ and every integer $s \ge 3N + 2$,
\[
  u_s \;\ge\; \frac{c_0}{N}, \qquad c_0 := \frac{\kappa^4}{48} = \frac{1}{62{,}208}.
\]
\end{lemma}

\begin{proof}
We step through five ranges of $s$:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item For $s \in [N+1, 2N]$: $u_s = p_s \ge \frac{\kappa}{N}$.
  \item For $s \in [2N+2, 3N+1]$: there are $s - 2N - 1$ indices $j \in [N+1, 2N]$ with $s - j \in [N+1, 2N]$, so $u_s \ge (s - 2N - 1)\frac{\kappa^2}{N^2}$.
  \item For $s \in [3N+2, 4N]$, write $s = 3N + 1 + t$ with $1 \le t \le N - 1$, so $i := s - j$ ranges over $[N + 1 + t, 2N + t]$ as $j$ ranges over $[N+1, 2N]$. If $1 \le t \le N/2$, then $[N+1+t, 2N]$ contains $N - t \ge N/2$ integers with $u_i \ge \frac{\kappa}{N}$, giving $u_s \ge \frac{\kappa^2}{2N}$. If $N/2 < t \le N - 1$, then $[2N + 1 + \lceil t/2 \rceil, 2N + t] \subseteq [2N+2, 3N+1] \cap [N+1+t, 2N+t]$ contains $\lfloor t/2 \rfloor$ integers each with $i - 2N - 1 \ge \lceil t/2 \rceil$; since $t \ge \frac{N+1}{2}$,
  \[
    \lfloor t/2 \rfloor \lceil t/2 \rceil = \lfloor t^2/4 \rfloor \ge \frac{t^2 - 1}{4} \ge \frac{(N+1)^2 - 4}{16} = \frac{N^2 + 2N - 3}{16} > \frac{N^2}{16},
  \]
  giving $u_s \ge \frac{\kappa}{N} \cdot \lfloor t^2/4 \rfloor \frac{\kappa^2}{N^2} > \frac{\kappa^3}{16 N}$.
  \item For $s \in [4N+1, 5N+1]$, write $s = 4N + t$ with $1 \le t \le N + 1$, so $i := s - j$ ranges over $[2N + t, 3N - 1 + t]$. If $1 \le t \le N/2$, then $[2N + \lceil N/2 \rceil + 1, 3N]$ contains $\lfloor N/2 \rfloor \ge N/3$ integers ($N \ge 14$) with $u_i \ge \frac{\kappa^2}{2N}$, giving $u_s \ge \frac{\kappa^3}{6N}$. If $N/2 < t \le N + 1$, then $[3N+2, 3N-1+t]$ contains $t - 2 \ge N/3$ integers ($N \ge 14$) with $u_i \ge \frac{\kappa^3}{16N}$, giving $u_s \ge \frac{\kappa^4}{48N} = \frac{c_0}{N}$.
  \item For $s \ge 5N + 2$, strong induction from $[3N+2, 5N+1]$ gives $u_s \ge \frac{c_0}{N}$ for all $s \ge 3N + 2$. \qedhere
\end{enumerate}
\end{proof}

\begin{lemma}[Elementary Dobrushin renewal contraction]
\label{lem:app_dobrushin}
Set $\eta_0 := c_0 \kappa = \frac{1}{373{,}248}$. For all $N \ge 14$ and every integer $s \ge 1$,
\[
  \left|u_s - \frac{1}{\mathbb{E}[X]}\right| \;\le\; \frac{4}{N} (1 - \eta_0)^{\lfloor \frac{s-1}{7N+1} \rfloor}.
\]
\end{lemma}

\begin{proof}
For each integer $t \ge 0$, set $B_t := \{t, t+1, \dots, t + 2N - 1\}$, $O(t) := \max_{B_t} u - \min_{B_t} u$, and for $m \ge t + 2N$ and $a \in B_t$, define
\[
  P_t(m, a) := \sum_{\substack{r \ge t + 2N \\ N+1 \le r - a \le 2N}} u_{m-r}\, p_{r-a} \;\ge\; 0.
\]
Substituting $u_{m-r} = \delta_{m,r} + \sum_{j=N+1}^{2N} p_j u_{m-j-r}$ verifies that $\tilde{u}_m := \sum_{a \in B_t} P_t(m, a) u_a$ satisfies the same recurrence as $u_m$ for $m \ge t + 2N$ (noting that $u_{m-j-r} = 0$ whenever $m - j \in B_t$, while the $\delta_{m,r}$ term supplies the $B_t$ boundary terms $p_{m-a} u_a$), hence $u_m = \sum_{a \in B_t} P_t(m, a) u_a$ identically and $\sum_{a \in B_t} P_t(m, a) = 1$ (testing the constant solution $u \equiv 1$).

For every $a \in [t+N, t+2N-1]$ and every $m \in B_{t+7N+1}$, every $r \in [a+N+1, a+2N]$ satisfies $t + 2N + 1 \le r \le t + 4N - 1$, hence $m - r \ge 3N + 2$. By Lemma~\ref{lem:app_lower}, $P_t(m, a) \ge N \cdot \frac{c_0}{N} \cdot \frac{\kappa}{N} = \frac{\eta_0}{N}$. Summing over all $N$ indices $a \in [t+N, t+2N-1]$ gives $\sum_{a \in B_t} \min\bigl(P_t(m_1, a), P_t(m_2, a)\bigr) \ge \eta_0$ for all $m_1, m_2 \in B_{t+7N+1}$, which implies the Dobrushin contraction $O(t + 7N + 1) \le (1 - \eta_0) O(t)$.

Setting $t_r := 1 + r(7N + 1)$ and $I_r := [\min_{B_{t_r}} u,\, \max_{B_{t_r}} u]$, every $s \ge t_r$ expresses $u_s$ as a convex combination of $\{u_a : a \in B_{t_r}\}$, so $I_{r+1} \subseteq I_r$, $u_s \in I_r$ for all $s \ge t_r$, and $|I_r| \le \frac{4}{N} (1 - \eta_0)^r \to 0$. Thus $u_\infty := \lim_{s \to \infty} u_s$ exists in $\bigcap_{r \ge 0} I_r$ with $|u_s - u_\infty| \le |I_r|$ for $r = \lfloor \frac{s-1}{7N+1} \rfloor$. Finally, setting $p_j := 0$ for $1 \le j \le N$, the conserved quantity $W_m := \sum_{a=0}^{2N-1} (\sum_{j=a+1}^{2N} p_j) u_{m-a}$ satisfies $W_0 = 1$ and $W_m - W_{m-1} = u_m - \sum_{j=N+1}^{2N} p_j u_{m-j} = 0$, so $1 = \lim_{m \to \infty} W_m = u_\infty \mathbb{E}[X]$, proving $u_\infty = 1/\mathbb{E}[X]$.
\end{proof}

\begin{lemma}[Explicit convergence rate for $y_m$]
\label{lem:app_ym}
With $\tilde{d}_j := 0$ for $j > 2N$, let $C_{\mathrm{main}} := \frac{-q(1/\mu)}{P(1/\mu)\,\mathbb{E}[X]} = \frac{1}{\mathbb{E}[X]} \sum_{j=N+1}^\infty (\tilde{b}_j^{\mathrm{full}} - \tilde{d}_j) \omega^j$. For all $N \ge 14$ and every integer $m \ge 32 N$,
\[
  \bigl|y_m - C_{\mathrm{main}}\bigr| \;\le\; 35{,}000 \exp\!\left(-\frac{\eta_0 m}{30 N}\right).
\]
\end{lemma}

\begin{proof}
From $(1 - \tilde{d}(u))(1 - \sum_{n \ge 1} \tilde{\alpha}_n u^n) = 1 - \sum_{j \ge N+1} \tilde{b}_j^{\mathrm{full}} u^j$, multiplying by $(1 - \tilde{d}(u))^{-1}$ and rescaling by $\omega^m$ gives $y_m = \sum_{j=N+1}^m (\tilde{b}_j^{\mathrm{full}} - \tilde{d}_j) \omega^j u_{m-j}$. Put $M := \lfloor m/2 \rfloor \ge 16 N$ and split
\[
  y_m - C_{\mathrm{main}} \;=\; \sum_{j=N+1}^m (\tilde{b}_j^{\mathrm{full}} - \tilde{d}_j) \omega^j \!\left(u_{m-j} - \frac{1}{\mathbb{E}[X]}\right) \;-\; \frac{1}{\mathbb{E}[X]} \sum_{j > m} (\tilde{b}_j^{\mathrm{full}} - \tilde{d}_j) \omega^j
\]
into the head $N+1 \le j \le M$ and the tail $j \ge M + 1$:
\begin{enumerate}[label=(\arabic*), leftmargin=2.4em]
  \item \emph{Head ($N+1 \le j \le M$):} Using $\sum_{j=N+1}^\infty |\tilde{b}_j^{\mathrm{full}} - \tilde{d}_j| \omega^j \le C_1'(1 + \|H\|_{r_0}) < 116$ and $\lfloor \frac{m - j - 1}{7N+1} \rfloor \ge \frac{M - 7N - 2}{7N+1} > \frac{m}{30 N}$ (for $N \ge 14$ and $m \ge 32N$), Lemma~\ref{lem:app_dobrushin} bounds the head by $\frac{464}{N} e^{-\frac{\eta_0 m}{30N}} < 34 e^{-\frac{\eta_0 m}{30N}}$.
  \item \emph{Tail ($j \ge M+1$):} Put $v_1 := e^{1.5/N} < r_0^{-1}$, so $\omega/v_1 < e^{-0.5/N}$. By the Mean Value Theorem on $(0, 1.5]$, $1 + \sum_{s=N+1}^\infty \tilde{b}_s v_1^s \le 2 + 1.5 e^{2.5 + 1.5 e^{1.5}} < 16{,}000$. Since $u_{m-j} + \frac{1}{\mathbb{E}[X]} \le 2$ and $\|H\|_{v_1^{-1}} \le \|H\|_{r_0} < 0.01$, the tail (combining both $M+1 \le j \le m$ and $j > m$) is bounded by
  \[
    2 (\omega/v_1)^{M+1} \cdot 16{,}000 \cdot 1.01 \;<\; 34{,}000\, e^{-\frac{m}{4N}} \;<\; 34{,}000\, e^{-\frac{\eta_0 m}{30N}}.
  \]
\end{enumerate}
Summing head and tail gives $|y_m - C_{\mathrm{main}}| < 35{,}000\, e^{-\frac{\eta_0 m}{30N}}$.
\end{proof}

\vspace{-0.4em}
\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\vspace{-0.4em}
\begin{thebibliography}{99}
\small
\setlength{\itemsep}{0.5pt plus 0.3pt minus 0.3pt}
\setlength{\parskip}{0pt}

\bibitem{Boyle2008}
M.~Boyle, \emph{Open problems in symbolic dynamics}, in \emph{Geometric and Probabilistic Structures in Dynamics}, Contemp.\ Math.\ \textbf{469}, Amer.\ Math.\ Soc., Providence, RI, 2008, pp.~69--118.

\bibitem{BoyleHandelman1991}
M.~Boyle and D.~Handelman, \emph{The spectra of nonnegative matrices via symbolic dynamics} (with Appendix~4 joint with K.~H.\ Kim and F.~W.\ Roush), Ann.\ of Math.\ (2) \textbf{133} (1991), no.~2, 249--316.

\bibitem{BoyleHandelman1993}
M.~Boyle and D.~Handelman, \emph{Algebraic shift equivalence and primitive matrices}, Trans.\ Amer.\ Math.\ Soc.\ \textbf{336} (1993), no.~1, 121--149.

\bibitem{BoyleSchmieding2016}
M.~Boyle and S.~Schmieding, \emph{Strong shift equivalence and the generalized spectral conjecture for nonnegative matrices}, Linear Algebra Appl.\ \textbf{498} (2016), 231--243.

\bibitem{BoyleSchmieding2024}
M.~Boyle and S.~Schmieding, \emph{Symbolic dynamics and the stable algebra of matrices}, in \emph{Groups and Graphs, Designs and Dynamics} (R.~A.\ Bailey, P.~J.\ Cameron, and Y.~Wu, eds.), London Math.\ Soc.\ Lecture Note Ser.\ \textbf{491}, Cambridge Univ.\ Press, Cambridge, 2024, pp.~266--422. Preprint: \url{https://arxiv.org/abs/2006.01051}

\bibitem{Goel2026BH2}
D.~Goel, \emph{The Boyle--Handelman (1993) generalized spectral conjecture holds over subfields for repeated non-real and negative-real Jordan blocks}, companion preprint, December 2026.\\Hexagon: \url{https://hexagonmath.org/2612.00797}\\Zenodo: \url{https://doi.org/10.5281/zenodo.24970312}

\bibitem{Johnson1981}
C.~R.\ Johnson, \emph{Row stochastic matrices similar to doubly stochastic matrices}, Linear and Multilinear Algebra \textbf{10} (1981), no.~2, 113--130.

\bibitem{KimOrmesRoush2000}
K.~H.\ Kim, N.~S.\ Ormes, and F.~W.\ Roush, \emph{The spectra of nonnegative integer matrices via formal power series}, J.\ Amer.\ Math.\ Soc.\ \textbf{13} (2000), no.~4, 773--806.

\bibitem{Laffey2012}
T.~J.\ Laffey, \emph{A constructive version of the Boyle--Handelman theorem on the spectra of nonnegative matrices}, Linear Algebra Appl.\ \textbf{436} (2012), no.~6, 1701--1709.

\bibitem{LoewyLondon1978}
R.~Loewy and D.~London, \emph{A note on an inverse problem for nonnegative matrices}, Linear and Multilinear Algebra \textbf{6} (1978), no.~1, 83--90.

\bibitem{McNewOrmes2015}
N.~McNew and N.~Ormes, \emph{Efficient realization of nonzero spectra by polynomial matrices}, Involve \textbf{8} (2015), no.~1, 1--24.

\bibitem{Suleimanova1949}
H.~R.\ Sule\u{\i}manova, \emph{Stochastic matrices with real characteristic numbers} (Russian), Dokl.\ Akad.\ Nauk SSSR (N.S.) \textbf{66} (1949), 343--345.

\end{thebibliography}
\end{document}